\documentclass[11pt]{amsart}
\IfFileExists{lmodern.sty}%
  {\usepackage[T1]{fontenc}\usepackage{lmodern}\usepackage{microtype}}%
  {\usepackage[expansion=false]{microtype}}
\usepackage{amssymb,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\DeclareMathSizes{10}{10}{7}{6}
\DeclareMathSizes{9}{9}{6}{6}
\DeclareMathSizes{8}{8}{6}{6}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Irrationality measures for dilogarithms of rational numbers},pdfauthor={Sean Litsey}}

\newcommand{\FormalizationURL}{https://github.com/slitsey/catalan-irrationality-measure}
\newcommand{\FormalizationLink}{\url{\FormalizationURL}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}

\newcommand{\Li}{\operatorname{Li}}
\newcommand{\lean}[1]{\nolinkurl{#1}}
\newcommand{\vG}{v_p^{\mathrm G}}
\newcommand{\Dlow}{\underline{D}}
\newcommand{\cont}{\operatorname{cont}}

\begin{document}

\title[Irrationality measures for $\Li_2(a/b)$]{Irrationality measures for dilogarithms of rational numbers}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{November 18, 2026}



\begin{abstract}
Let $\mu$ denote the irrationality exponent. For coprime integers $a$ and $b$ with $0<2|a|\le b$ we prove an
explicit upper bound for $\mu(\Li_2(a/b))$ whenever an explicit margin $\eta(a,b)$ is positive. The margin is the sum of
a closed-form arithmetic rate in $\log b$, $\log|a|$ and $\log|b-a|$ and a piecewise affine decay rate in
$\log(b/|a|)$. For example $\mu(\Li_2(1/2))\le228.26$, $\mu(\Li_2(1/3))\le21.52$, $\mu(\Li_2(1/4))\le15.16$,
$\mu(\Li_2(1/5))\le12.90$, $\mu(\Li_2(-1/2))\le13.92$ and $\mu(\Li_2(-1/3))\le11.89$. As far as we know these
are the first irrationality measures for these numbers. For the numerator $2$ we obtain finite measures for
$\Li_2(2/b)$ for every odd $b\ge13$ and for $\Li_2(-2/b)$ for every odd $b\ge11$. As far as we know this proves for the
first time that $\Li_2(-2/11)$, $\Li_2(-2/13)$ and $\Li_2(-2/15)$ are irrational. The same holds for $\Li_2(-3/50)$,
$\Li_2(4/167)$ and $\Li_2(-4/177)$. For $6\le b\le20$ the bounds improve those of Rhin and Viola, for instance
from $783.29$ to $11.72$ at $b=6$ and from $11.94$ to $9.36$ at $b=20$. For $\Li_2(-1/b)$
with $5\le b\le20$ they improve the bounds that follow from Rhin and Viola's linear independence measures. The
approximations are Tang's normalized Hankel determinants. Liu and Tan and Zhang used them, with an arithmetic rate of
the same shape, to prove irrationality of $\Li_2(\pm1/k)$ and of $\Li_2(p/q)$ in explicit
ranges. A measure needs more. We prove that the determinants do not vanish at rational points for a band of primes
of positive density, and we prove decay on an exponentially small neighbourhood of $\Li_2(a/b)$ by a dual
certificate for a logarithmic energy problem with capped lattice charges. Concavity of the dual and a transport in
$\log(b/|a|)$ make the decay bound uniform from finitely many certificates. The proof is formalized in Lean~4.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The result}
The \emph{irrationality exponent} $\mu(\xi)$ of a real number $\xi$ is the infimum of the real numbers $\mu$ such that
$|\xi-p/q|>q^{-\mu}$ for all integers $p$ and all sufficiently large integers $q$. It does not change when $\xi$ is
multiplied by a nonzero rational number or translated by a rational number. A finite bound for $\mu(\xi)$ is an
irrationality measure for $\xi$, and it shows that $\xi$ is irrational. The dilogarithm is
\[
 \Li_2(x)=\sum_{k\ge1}\frac{x^k}{k^2}\qquad(|x|\le1).
\]

Let $a$ and $b$ be coprime integers with $b>0$ and $0<2|a|\le b$. Put
\[
 \lambda=\frac ab,\qquad t=\log\frac b{|a|},\qquad s=\operatorname{sign}a,
\]
and define the \emph{arithmetic rate}
\begin{equation}\label{eq:crate}
 c(a,b)=c_0+\frac83\log b-6\log|a|-\frac94\log|b-a|,
\end{equation}
where
\begin{equation}\label{eq:c0}
 c_0=28\log2-\frac92\log3-\frac{139}{12}=2.8810324\ldots
\end{equation}
Let $M=98/39$. In Section~\ref{sec:uniform} we define, from a finite table of certified data, an explicit function
$\Dlow_s(t,\rho)$ of the sign $s$, of $t\ge\log2$ and of $\rho>0$. It is the largest of finitely many numbers, each
of which is affine in $t$ on an interval. The table has $37$ nodes and $419$ entries. A summary is in
Appendix~\ref{app:table}, and the full table is part of the formal statement.

\begin{theorem}\label{thm:main}
Let $a,b$ be coprime integers with $b>0$ and $0<2|a|\le b$, and let $\rho>0$. Suppose that
$\eta=\Dlow_s(t,\rho)+c(a,b)>0$. Then for every
\[
 \mu>\rho\cdot\max\Bigl(\frac2\eta,\frac1M\Bigr)
\]
there is an integer $q_0$ such that
\[
 \Bigl|\Li_2\Bigl(\frac ab\Bigr)-\frac pq\Bigr|>q^{-\mu}
\]
for all integers $p$ and all integers $q\ge q_0$. In particular $\mu(\Li_2(a/b))\le\rho\max(2/\eta,1/M)$.
\end{theorem}

Theorem~\ref{thm:main} has been verified in the Lean~4 proof assistant, together with every theorem, proposition and
lemma used in its proof. The formal proof has no unproved steps and uses only the standard axioms.
Section~\ref{sec:lean} describes it. The remarks are not part of the formal proof. The use of AI in this work is
disclosed at the end of the paper.

The numbers in the following corollaries are evaluations of the formula of Theorem~\ref{thm:main} at one admissible
$\rho$. They are rounded up in the last digit.

\begin{corollary}\label{cor:table}
For the numbers $x$ in Table~\ref{tab:values} the bound $\mu(x)\le\mu_0$ holds with the stated $\mu_0$, in the plain
form of Theorem~\ref{thm:main}.
\end{corollary}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.1}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r|rrr|rrr@{}}
\toprule
 & \multicolumn{3}{c|}{$x=\Li_2(1/k)$} & \multicolumn{3}{c}{$x=\Li_2(-1/k)$}\\
$k$ & $\mu_0$ & RV & Hata & $\mu_0$ & RV & Hata\\
\midrule
$2$ & $228.26$ & -- & -- & $13.92$ & -- & --\\
$3$ & $21.52$ & -- & -- & $11.89$ & -- & --\\
$4$ & $15.16$ & -- & -- & $10.98$ & -- & --\\
$5$ & $12.90$ & -- & -- & $10.37$ & $62.69$ & $228.62$\\
$6$ & $11.72$ & $783.29$ & -- & $10.01$ & $44.51$ & $55.94$\\
$7$ & $11.02$ & $69.69$ & $95.07$ & $9.76$ & $33.76$ & $35.84$\\
$8$ & $10.49$ & $47.43$ & $51.08$ & $9.57$ & $26.06$ & $27.39$\\
$9$ & $10.14$ & $30.44$ & $33.13$ & $9.42$ & $21.88$ & $22.66$\\
$10$ & $9.85$ & $24.04$ & $25.24$ & $9.30$ & $19.24$ & $19.75$\\
$11$ & $9.66$ & $19.80$ & $21.19$ & $9.20$ & $17.42$ & $17.77$\\
$12$ & $9.54$ & $17.60$ & $18.54$ & $9.11$ & $16.08$ & $16.33$\\
$13$ & $9.40$ & $16.29$ & $16.65$ & $9.16$ & $15.05$ & $15.24$\\
$14$ & $9.32$ & $15.13$ & $15.27$ & $9.14$ & $14.23$ & $14.42$\\
$15$ & $9.32$ & $14.40$ & $14.48$ & $9.16$ & $13.58$ & $13.75$\\
$16$ & $9.33$ & $13.71$ & $13.81$ & $9.16$ & $13.06$ & $13.20$\\
$17$ & $9.34$ & $13.18$ & $13.24$ & $9.20$ & $12.61$ & --\\
$18$ & $9.32$ & $12.71$ & $12.76$ & $9.23$ & $12.23$ & --\\
$19$ & $9.34$ & $12.30$ & -- & $9.26$ & $11.90$ & --\\
$20$ & $9.36$ & $11.94$ & -- & $9.29$ & $11.62$ & --\\
\bottomrule
\end{tabular}
\caption{Bounds $\mu(x)\le\mu_0$ from Theorem~\ref{thm:main}, with the published bounds. For $\Li_2(1/k)$ the
column RV is Rhin and Viola \cite[pp.~434--435]{RhinViola05}. For $\Li_2(-1/k)$ it is $\nu+1$, where $\nu$ is their
linear independence measure of $1$, $\Li_1(-1/k)$, $\Li_2(-1/k)$ \cite[Table~1]{RhinViola19}. The columns Hata are
\cite[Tables~1 and~2, p.~386]{Hata93dilog}. Published values are rounded to two decimals.}\label{tab:values}
\end{table}

For the numerator $2$ the theorem covers two full ranges of odd denominators.

\begin{corollary}\label{cor:two}
$\Li_2(2/b)$ has a finite irrationality measure for every odd $b\ge13$, and $\Li_2(-2/b)$ for every odd $b\ge11$. For
the numbers $x$ in Tables~\ref{tab:two} and~\ref{tab:larger} the bound $\mu(x)\le\mu_0$ holds with the stated $\mu_0$.
In particular $\Li_2(-2/11)$, $\Li_2(-2/13)$, $\Li_2(-2/15)$, $\Li_2(-3/50)$, $\Li_2(4/167)$ and $\Li_2(-4/177)$ are
irrational.
\end{corollary}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.1}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r|rl|rl@{}}
\toprule
 & \multicolumn{2}{c|}{$x=\Li_2(2/b)$} & \multicolumn{2}{c}{$x=\Li_2(-2/b)$}\\
$b$ & $\mu_0$ & entries & $\mu_0$ & entries\\
\midrule
$11$ & -- & & $110.29$ & $308$\\
$13$ & $2408.00$ & $31$ & $65.00$ & $308,328$\\
$15$ & $127.11$ & $13$ & $49.03$ & $328$\\
$17$ & $72.41$ & $19$ & $41.07$ & $328,348$\\
$19$ & $53.50$ & $46$ & $36.13$ & $328,348$\\
$21$ & $44.00$ & $43,62$ & $32.75$ & $328,348$\\
$23$ & $38.02$ & $60$ & $30.28$ & $328,348$\\
$25$ & $34.06$ & $72$ & $28.39$ & $348$\\
$27$ & $31.29$ & $69,91$ & $27.01$ & $348,369$\\
$29$ & $29.14$ & $69,89$ & $25.87$ & $348,369$\\
$31$ & $27.40$ & $68,88$ & $24.92$ & $348,369$\\
$33$ & $25.98$ & $87$ & $24.12$ & $348,369$\\
$35$ & $24.85$ & $86,102$ & $23.42$ & $348,369$\\
$37$ & $23.89$ & $102$ & $22.81$ & $348,369$\\
$39$ & $23.08$ & $117$ & $22.27$ & $348,369$\\
$41$ & $22.41$ & $117,136$ & $21.80$ & $369$\\
\bottomrule
\end{tabular}
\caption{Bounds $\mu(x)\le\mu_0$ from Theorem~\ref{thm:main} for the numerator $2$. The columns ``entries'' give the
zero-based indices of the table entries of the candidate. One index is a transport from that entry with $m=0$. Two
indices are an interpolation.}\label{tab:two}
\end{table}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.1}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r|rl|rr@{}}
\toprule
$x$ & $\mu_0$ & entries & Tan--Zhang & Liu\\
\midrule
$\Li_2(-3/50)$ & $12476.00$ & $349,370$ & $q\ge60$ & $k\ge62$\\
$\Li_2(4/167)$ & $14121.72$ & $137,147$ & $q\ge168$ & $k\ge183$\\
$\Li_2(-4/177)$ & $7834.47$ & $137,147$ & $q\ge178$ & $k\ge194$\\
\bottomrule
\end{tabular}
\caption{Bounds from Theorem~\ref{thm:main} for larger numerators. The last two columns give the ranges of
denominators in which Tan and Zhang \cite[Table~1]{TanZhang26} and Liu \cite{LiuLi2Rational} prove irrationality for the
same numerator.}\label{tab:larger}
\end{table}

No irrationality measure for any $\Li_2(\pm2/b)$ was published before, as far as we know. Liu proves that
$\Li_2(2/k)$ is irrational for $k\ge13$ and $\Li_2(-2/k)$ for $k\ge16$ \cite{LiuLi2Rational}. Tan and Zhang prove it for
$q\ge12$ and $q\ge16$ \cite[Table~1]{TanZhang26}. Their ranges include every denominator, ours only those coprime to
the numerator. For $\Li_2(2/b)$ with odd $b$ all three ranges start at $b=13$. For $\Li_2(-2/b)$ ours starts at $b=11$,
and the first irrationality proofs are those of $\Li_2(-2/11)$, $\Li_2(-2/13)$ and $\Li_2(-2/15)$. The three points of
Table~\ref{tab:larger} lie below the ranges of both Tan and Zhang and Liu, so their irrationality is also new as far as
we know. Their margins are below $10^{-2}$, and the measures are large. The theorem gives no measure for $\Li_2(2/b)$
with $b\in\{5,7,9,11\}$ or for $\Li_2(-2/b)$ with $b\in\{5,7,9\}$.

\begin{remark}[larger numerators]\label{rem:numerators}
Evaluating the formula for $3\le|a|\le7$ and $b<4000$ gives a positive margin for every $b$ coprime to $a$ from
$b=55,167,424,953,2046$ on for $a=3,\dots,7$, and from $b=50,177,437,971,2069$ on for $a=-3,\dots,-7$. For $b\ge4000$
the transport of Remark~\ref{rem:large} has a positive margin at $b=4000$, and its margin increases with $b$. Tan and
Zhang prove irrationality from $q=54,168,418,1038,2233$ and from $q=60,178,434,1058,2256$ \cite[Table~1]{TanZhang26}.
So the evaluation gives new irrational values for the numerators $-3$, $\pm4$, $\pm6$ and $\pm7$ just below
their thresholds, and none for $3$ and $\pm5$. Table~\ref{tab:larger} lists the first of them for $-3$ and $\pm4$. This remark rests on a floating-point evaluation of the margin at each $b$ and is not
part of the formal proof.
\end{remark}

\begin{remark}[large denominators]\label{rem:large}
For fixed $a$ the margin $\eta$ tends to infinity with $b$. Let $(\rho_k,D_k)$ be an entry of the lattice node
$\frac1{403}$. For $b\ge403|a|$ the transport with slope $m=1$ from this entry is a candidate with
$D=D_k+t-\log403$, and $c(a,b)=\frac5{12}\log b+O_a(1)$. So $\eta\ge\frac{17}{12}\log b+O_a(1)$, and
Theorem~\ref{thm:main} gives a finite measure for every large $b$ coprime to $a$. For $a=\pm1$ a numerical evaluation
of the margin for $2\le b\le403$ finds it positive, with minimum $0.1362\ldots$ at $b=2$. This remark is not part of
the formal proof.
\end{remark}

\subsection{Background}\label{ssec:background}
\emph{Classical results.} The values of polylogarithms at algebraic points are values of $G$-functions. Their
arithmetic was studied by Siegel's method and by Pad\'e approximation, and we refer to the introduction of
\cite{RhinViola05} for this history. Ap\'ery proved that $\zeta(2)=\Li_2(1)$ is irrational \cite{Apery79}, and Beukers
gave his integral proof \cite{Beukers79}. Hata constructed rational approximations to $\Li_2(1/s)$ and proved its
irrationality for every integer $s\ge7$ and $s\le-5$ \cite{Hata93dilog}. He also gave irrationality measures for
$7\le s\le18$ and $-16\le s\le-5$, from $\mu(\Li_2(1/7))<95.07$ to $\mu(\Li_2(1/18))<12.76$ and from
$\mu(\Li_2(-1/5))<228.62$ to $\mu(\Li_2(-1/16))<13.20$. Rhin and Viola extended their permutation group method from $\zeta(2)$
\cite{RhinViola96} to double integrals for the dilogarithm \cite{RhinViola05}. They proved that $\Li_2(1/6)$ is
irrational with $\mu(\Li_2(1/6))<783.29036$, and they improved Hata's measures for $7\le s\le18$. Their table gives
$\mu(\Li_2(1/s))<11.94109$ at $s=20$, and their general theorem gives $\mu(\Li_2(1/s))<16.14$ for all $s\ge15$. They
also proved that $\Li_2(r/s)$ is irrational for every $r\ge1$ and every $s$ larger than an explicit $s_1(r)$, for
instance for $r=2$ and $s\ge51$. Later they proved the linear independence of $1$, $\Li_1(r/s)$ and $\Li_2(r/s)$ for
positive and negative arguments \cite{RhinViola19}. For $-20\le s\le-5$ they gave linear independence measures $\nu$
of $1$, $\Li_1(1/s)$ and $\Li_2(1/s)$. Taking the coefficient of $\Li_1$ to be zero gives
$\mu(\Li_2(1/s))\le\nu+1$, for instance $62.69$ at $s=-5$ and $11.62$ at $s=-20$. These bounds are below Hata's for
every $-16\le s\le-5$. For $\zeta(2)$ itself the best measure is now Giraudin's $5.0193784$
\cite{Giraudin26}, after Zudilin's $5.095412$ \cite{Zudilin14}.

\emph{Small arguments.} The arguments $\pm1/2$, $\pm1/3$, $\pm1/4$ and $1/5$ are out of reach of the
classical forms. Calegari, Dimitrov and Tang recorded the irrationality of $\Li_2(1/2)$ among the open cases
\cite[Remark~2.8.2 and \S15.2]{CDT2024}. Prellberg proved that $\Li_2(-1/4)$, $\Li_2(1/5)$ and $\Li_2(-1/3)$ are
irrational by refinements of the constructions of Rhin and Viola and of Viola and Zudilin \cite{Prellberg26}. Qian Tang
adapted Fauzan's Hankel determinants for $\zeta(5)$ \cite{Fauzan2026} to the dilogarithm. His Lean formalization proves
that $\Li_2(1/2)$ is irrational \cite{TangLi2}. Ruiyi Zhang gave an independent proof \cite{ZhangLi2Half}. His
approximations are determinants of moments of $1/(xy-2)$. He bounds them by a logarithmic energy on an ellipse,
certified in interval arithmetic, and proves nonvanishing by a Lucas congruence modulo $83$.

\emph{The most recent work.} Si-Qi Liu extended Tang's method in a Lean formalization \cite{LiuLi2Rational}. He
proves that $\Li_2(1/k)$ is irrational for every $k\ge2$ and $\Li_2(-1/k)$ for every $k\ge1$. He also proves
irrationality of $\Li_2(\pm p/q)$ for $p\le4$ beyond explicit denominators, and for every $p\ge5$ when
$q\ge0.1851\,p^{84/17}$. Tan and Zhang proved that $\Li_2(p/q)$ is irrational whenever $q>(4e^4/27)p^3$, by the
Rhin--Viola integrals \cite{TanZhang26}. With Liu's construction and new comparison measures they lowered the
thresholds for $p\le7$, for instance to $q\ge418$ for $p=5$. They quote the arithmetic rate of Liu's polynomials as
$\frac83\log q-\frac94\log(q-\epsilon p)-6\log p+\frac{72}{25}$ for $\Li_2(\epsilon p/q)$ \cite[(2.2)]{TanZhang26}. This
is the rate \eqref{eq:crate} with the constant $\frac{72}{25}$ in place of $c_0$, and $c_0>\frac{72}{25}$. These
results prove irrationality. Neither states an irrationality measure. Theorem~\ref{thm:main} uses the same polynomials
and the same denominators, and it gives a measure. As far as we know, no irrationality measure for $\Li_2(1/k)$ with
$2\le k\le5$, for $\Li_2(-1/k)$ with $2\le k\le4$, or for any $\Li_2(\pm2/b)$ was published before.
Table~\ref{tab:values} compares our bounds with the published ones. At every $k$ where a published bound exists, the
best published bound is that of Rhin and Viola, and ours is smaller. For $\Li_2(1/k)$ with $6\le k\le20$ the
improvement runs from $783.29$ to $11.72$ at $k=6$ and from $11.94$ to $9.36$ at $k=20$. For $\Li_2(-1/k)$ with
$5\le k\le20$ it runs from $62.69$ to $10.37$ at $k=5$ and from $11.62$ to $9.29$ at $k=20$.

\emph{Recent results.} Since September 2026 several new results have appeared in this area, some obtained with AI
systems. In October 2026 OpenAI proved that Catalan's constant is irrational \cite{OpenAI2026} and that $\mu(\pi)=2$
\cite{OpenAIPi2026}, both with Lean formalizations. Liu, Jiang and Zhang proved $\mu(\log r)=2$ for rational $r>0$,
$r\ne1$ \cite{LiuJiangZhang26}. Their method needs a number that is a period of a one-dimensional group, and we do
not know how to apply it to $\Li_2(a/b)$. Fauzan proved that $\zeta(5)$ is irrational \cite{Fauzan2026}, and Lai
combined Fauzan's determinants with simultaneous approximations to show that $1$, $\zeta(3)$ and $\zeta(4)$ are
linearly independent \cite{Lai2026}.

\emph{The method.} The measure method we use, a family of integer polynomials whose values near the constant are
small and nonzero, is a one-variable form of the criteria of Nesterenko \cite{Nesterenko85} used by Ball and Rivoal
\cite{BallRivoal01}. Determinants of growing size go back to Zudilin's determinantal approach \cite{Zudilin}. The
arithmetic of the coefficients is handled prime by prime, as in the work of Hata \cite{Hata93dilog} and of Rhin and
Viola \cite{RhinViola96,RhinViola05}. The size of the determinants is controlled by Andr\'eief's identity
\cite{Forrester2018Andreief} and a logarithmic energy problem with an external field \cite{SaffTotik}.

\subsection{The companion papers}
This paper applies one method to a fifth family of constants. The method consists of Hankel or L\"owner
determinants, denominators bounded prime by prime, decay proved through an energy problem, and a formal proof of every
step. The first companion paper \cite{Litsey2026} refines OpenAI's determinant for Catalan's constant. The second
\cite{Litsey2026b} uses L\"owner determinants of digamma combinations. The third \cite{Litsey2026c} proves a measure
for $\zeta(5)$ with Fauzan's determinants, and the fourth \cite{Litsey2026d} proves measures on the plane spanned by
$\zeta(3)$ and $\pi^4$ with Lai's determinants. The dual certificate of Section~\ref{sec:decay} extends the one of
\cite{Litsey2026d}, and the comparison measures are of the arcsine type used in \cite{Litsey2026c}. We use the
definitions of $\mu$, the measure criterion and the potential-theoretic language of these papers. The construction is
Tang's, with his notation.

\subsection{What a measure requires}\label{ssec:require}
Tang's polynomials $Q_n$ have degree at most $2n$, and their values at $\xi=\Li_2(\lambda)$ are Hankel determinants of
a linear functional. Let $p/q$ be a rational close to $\xi$. Three estimates are needed at sizes $n$ of order
$\log q$.
\begin{enumerate}[label=(\roman*)]
\item \emph{Denominators.} A rational factor $d_n$ with $d_n\tilde Q_n\in\Z[X]$ primitive and $\log d_n\le-(c+o(1))n^2$,
 where $\tilde Q_n$ is Tang's normalization of $Q_n$.
 The factor removes a large common divisor of the coefficients.
\item \emph{Decay on a neighbourhood.} $|\tilde Q_n(x)|\le e^{-(D-o(1))n^2}$ for every real $x$ with
 $|x-\xi|\le e^{-(\rho+o(1))n}$, not only at $x=\xi$.
\item \emph{Nonvanishing.} $Q_n(p/q)\ne0$ for some $n$ in a range of length $O(\log q)$ above the size where (i) and
 (ii) beat $q^{2n}$.
\end{enumerate}
Then $\mu(\xi)\le\rho\max(2/(D+c),\beta)$, where $\beta$ measures how sparse the sizes with nonvanishing are. Item
(i) is known. It is the rate of Liu's construction \cite{LiuLi2Rational,TanZhang26}. The irrationality proofs of
Tang and Liu need decay at the point $\xi$ only, and nonvanishing on the line $n=\ell-1$ through the primes $\ell$. That
line has one prime per size, and it would give $\beta=1$. A measure needs the decay on a neighbourhood, for each
$a/b$, and nonvanishing at sizes of positive density.

\subsection{New ideas}
We keep Tang's determinants and the known arithmetic rate. The proof rests on the following ideas.
\begin{enumerate}[leftmargin=*]
\item \emph{Nonvanishing on a band of primes.} For every prime $\ell$ with $n/13<\ell<4n/3$, outside a finite set
 and three residues of $n$, one of $Q_n$ and $Q_{n+1}$ is nonzero at every rational whose denominator is not
 divisible by $\ell^2$ (Theorem~\ref{thm:NV}). The proof reduces the Hankel matrix modulo $\ell$ in a basis adapted to the
 residue classes of the poles. Its reduction is a product of finitely many Hankel determinants of local weights, the
 type constants, times a binomial tail in the tied case. The type constants are rational functions of $\lambda$. We
 prove that each is nonzero at every rational $\lambda$ with $0<|\lambda|\le\frac12$ by its leading terms at $0$, $1$
 and $\infty$ and one reduction modulo a prime (Theorem~\ref{thm:types}).
\item \emph{A measure criterion for a band of primes.} The primes of the band have total logarithmic mass
 $2(\frac43-\frac1{13})n=Mn$ with multiplicity two. An averaging argument over $n$ removes the exceptional residues, and
 the measure becomes $\rho\max(2/\eta,1/M)$ (Theorem~\ref{thm:criterion}). When $\eta\le2M$, nonvanishing costs nothing.
\item \emph{Decay on a neighbourhood by a capped dual.} We write the Hankel determinant at $\xi+\varepsilon$ by Heine's
 formula as a sum over configurations of $2n$ charges. The charges sit on the positive integers, at most two per site,
 or on a contour, and the perturbation adds charges at the poles $-j$, at most one per site. A positive measure
 $\sigma$ of mass $2$ and a level $\theta$ give an explicit upper bound for the rate, in which the caps enter as the
 penalties $2\int(V-2U^\sigma-\theta)_+$ and $\int(A_\rho-\theta)_+$ (Theorem~\ref{thm:LD}). For $\lambda>0$ we use the
 lattice alone. For $\lambda<0$ a bent contour through $0$ captures a cancellation that the lattice does not see.
\item \emph{Uniformity in the argument.} The dual value depends on $\lambda$ only through $t=\log(1/|\lambda|)$ and the
 sign, and it is jointly concave in the datum, $t$ and $\rho$. Lowering the level by $m\Delta$ transports a datum from
 $t$ to $t+\Delta$ at the cost $(4+m)\Delta$ in $\rho$, with gain $(2m-m^2)\Delta$. So $37$ certified data give a decay
 bound for every $\lambda$ with $|\lambda|\le\frac12$, of either sign (Theorem~\ref{thm:U}).
\item \emph{Rigorous certification of the decay bounds.} Each of the $419$ lower bounds for the dual value is proved by
 finitely many inequalities in rational arithmetic. The potentials and energies of the comparison measures have closed
 forms, and the penalty integrals are computed from the sign pattern of the field, proved on Taylor cells with explicit
 remainders (Section~\ref{ssec:cert}).
\end{enumerate}
The denominator bound of Section~\ref{sec:content} has the shape of the rate of Liu's construction. We derive it from
one valuation bound valid at every prime (Theorem~\ref{thm:K}) and from Tang's local bounds at the other primes. For
the medium primes we evaluate Tang's profile integral in closed form, and this gives the constant
$c_0=28\log2-\frac92\log3-\frac{139}{12}$.

\subsection{Organization}
Section~\ref{sec:construction} recalls Tang's construction. Section~\ref{sec:criterion} proves the measure criterion.
Section~\ref{sec:content} bounds the denominators, Section~\ref{sec:nv} proves the nonvanishing, Section~\ref{sec:decay}
proves the decay for one datum, and Section~\ref{sec:uniform} makes it uniform in $t$. Section~\ref{sec:proof} proves
Theorem~\ref{thm:main} and Corollary~\ref{cor:table}. Section~\ref{sec:tangproofs} proves Tang's local bounds and the
closed form of the medium-prime constant. Section~\ref{sec:lean} describes the formalization. The disclosure of AI use
follows it.

\subsection{Notation}
We write $v_p$ for the $p$-adic valuation and $\vG$ for the Gauss valuation of a polynomial, the minimum of the
valuations of its coefficients. We write $y_+=\max(y,0)$. Throughout, $\lambda=a/b$ is as in Theorem~\ref{thm:main},
$\xi=\Li_2(\lambda)$, $t=\log(1/|\lambda|)$ and $s=\operatorname{sign}\lambda$. For a positive measure $\sigma$ on $\C$
with compact support, $U^\sigma(z)=\int\log(1/|z-y|)\,d\sigma(y)$ is its logarithmic potential and
$I(\sigma)=\int U^\sigma d\sigma$ its energy.

\section{Tang's construction}\label{sec:construction}

We recall the construction of \cite{TangLi2}, for a rational $\lambda$ with $0<|\lambda|<1$. Put
$D_m(x)=\prod_{i=1}^m(x+i)$ and
\[
 \tau_j=\sum_{c=1}^j\frac{\lambda^c}{c^2},\qquad \Li_{-k}(\lambda)=\sum_{x\ge1}x^k\lambda^x\in\Q .
\]
The second sum is a rational function of $\lambda$. For a variable $X$ define a $\Q$-linear functional $\Lambda_X$ on
the rational functions whose poles are simple and lie at negative integers by
\begin{equation}\label{eq:functional}
 \Lambda_X(x^k)=(k+1)\Li_{-k}(\lambda)\ \ (k\ge0),\qquad \Lambda_X\Bigl(\frac1{x+j}\Bigr)=j\lambda^{-j}(X-\tau_j)\ \ (j\ge1),
\end{equation}
extended by polynomial division and partial fractions. Its values are affine in $X$. At $X=\xi$ it has the closed
form
\begin{equation}\label{eq:sumform}
 \Lambda_\xi(R)=\sum_{x\ge1}\lambda^x\,(xR(x))' ,
\end{equation}
since $(x\cdot x^k)'=(k+1)x^k$ and $\sum_{x\ge1}\lambda^x j(x+j)^{-2}=j\lambda^{-j}(\xi-\tau_j)$. Let
\[
 W_n(x)=\frac{D_n(x)^3}{D_{4n}(x)},\qquad Q_n(X)=\det\bigl[\Lambda_X(W_n(x)\,x^{i+j})\bigr]_{0\le i,j<2n}.
\]
The entries are affine in $X$, so $\deg Q_n\le2n$. The function $W_n$ has simple poles at $-j$ for $n<j\le4n$, with
residues
\begin{equation}\label{eq:residue}
 r_j=\operatorname{Res}_{x=-j}W_n,\qquad |r_j|=\frac{((j-1)!)^2}{((j-n-1)!)^3(4n-j)!}.
\end{equation}
With $S_n=(4n)!/(n!)^3$ and $F_n=\prod_{i<2n}(i!)^2$ Tang normalizes
\[
 \tilde Q_n=\frac{S_n^{2n}}{F_n}Q_n\in\Q[X],
\]
and he writes $\tilde Q_n=\cont(\tilde Q_n)\,P_n$ with $P_n\in\Z[X]$ primitive and $\cont(\tilde Q_n)$ a positive
rational, its content. We put $\tilde d_n=1/\cont(\tilde Q_n)$. Then $P_n=\tilde d_n\tilde Q_n$, and for every rational
$p/q$ the number $q^{2n}P_n(p/q)$ is an integer.

\begin{lemma}[Heine's formula]\label{lem:heine}
For a linear functional $\Phi$ on polynomials,
\[
 \det[\Phi(x^{i+j})]_{0\le i,j<N}=\frac1{N!}\,\Phi^{\otimes N}\Bigl(\prod_{1\le k<l\le N}(x_k-x_l)^2\Bigr).
\]
\end{lemma}

\begin{proof}
Expand the square of the Vandermonde determinant $\det[x_k^i]$ and apply $\Phi$ in each variable.
\end{proof}

By \eqref{eq:sumform} the value $Q_n(\xi)$ is the Hankel determinant of the functional
$T\mapsto\sum_{x\ge1}\lambda^x(xW_nT)'(x)$. Andr\'eief's identity \cite{Forrester2018Andreief} is the same
statement for a functional given by a measure.

\section{The measure criterion}\label{sec:criterion}

The criterion turns decay on a neighbourhood and nonvanishing on a band of primes into a measure. It is the form of
the criterion of the companion papers \cite{Litsey2026d} in which the sizes with nonvanishing are selected by primes of
positive density.

\begin{definition}\label{def:band}
Let $(P_n)_{n\ge1}$ be polynomials with rational coefficients and $0<\alpha<\beta$. A \emph{band nonvanishing datum} for
$(P_n)$ on $(\alpha,\beta)$ consists of a finite set $B$ of primes, sets $R_\ell$ of at most three residues modulo
$\ell$, and an integer $n_0$, with the following property. Let $\ell\notin B$ be a prime and $n\ge n_0$ with
$\alpha(n+1)<\ell<\beta n$ and $n\bmod\ell\notin R_\ell$. Then for all integers $p$ and $q>0$ with $\ell^2\nmid q$,
\[
 P_n(p/q)\ne0\quad\text{or}\quad P_{n+1}(p/q)\ne0 .
\]
\end{definition}

\begin{theorem}[measure criterion]\label{thm:criterion}
Let $\xi$ be real, $\kappa>0$, $\rho>0$, $\eta>0$ and $0<\alpha<\beta$. Let $P_n\in\Z[X]$ with $\deg P_n\le\kappa n$.
Suppose that for every $\varepsilon>0$ and all large $n$
\[
 |P_n(\xi+u)|\le e^{-(\eta-\varepsilon)n^2}\qquad\text{whenever } |u|\le e^{-(\rho+\varepsilon)n},
\]
and that $(P_n)$ has a band nonvanishing datum on $(\alpha,\beta)$. Put $M=2(\beta-\alpha)$. Then for every
$\mu>\rho\max(\kappa/\eta,1/M)$ there is $q_0$ with $|\xi-p/q|>q^{-\mu}$ for all integers $p$ and all $q\ge q_0$.
\end{theorem}

The proof uses three lemmas. The first is the contrapositive of Definition~\ref{def:band}.

\begin{lemma}\label{lem:pairdiv}
Let $S$ be a finite set of primes $\ell\notin B$ with $\alpha(n+1)<\ell<\beta n$, $n\ge n_0$ and $n\bmod\ell\notin R_\ell$.
If $P_n(p/q)=P_{n+1}(p/q)=0$ with $q>0$, then $\prod_{\ell\in S}\ell^2$ divides $q$.
\end{lemma}

\begin{lemma}[averaging]\label{lem:average}
For integers $N,H\ge1$ there is $n\in[N,N+H)$ with
\[
 \sum_{\substack{\ell\le2N+2H\\ n\bmod\ell\in R_\ell}}\log\ell\le3\log(2N+2H)\bigl(1+\log(2N+2H)\bigr)+\frac{6(N+H)\log4}H .
\]
\end{lemma}

\begin{proof}
For a prime $\ell$ the number of $n\in[N,N+H)$ with $n\bmod\ell\in R_\ell$ is at most $3(H/\ell+1)$. Summing
$\log\ell$ over these pairs gives at most $3H\sum_{\ell\le x}(\log\ell)/\ell+3\sum_{\ell\le x}\log\ell$ with
$x=2N+2H$. The first sum is at most $\log x\,(1+\log x)$ by the harmonic bound, and the second is at most $x\log4$ by
Chebyshev's bound. Some $n$ is at or below the average.
\end{proof}

\begin{lemma}[band mass]\label{lem:mass}
For every $\varepsilon>0$ and all large $N$ there are $n\in[N,(1+\varepsilon)N]$ and a set $S$ as in
Lemma~\ref{lem:pairdiv} with $\sum_{\ell\in S}2\log\ell\ge(M-\varepsilon)n$.
\end{lemma}

\begin{proof}
By the prime number theorem, $\sum_{\alpha(n+1)<\ell<\beta n}\log\ell\ge(\beta-\alpha-\varepsilon/4)n$ for large $n$
\cite{Davenport}. Removing the finite set $B$ costs $O(1)$. Lemma~\ref{lem:average} with $H=\lceil\varepsilon N\rceil$
gives an $n$ for which the primes with $n\bmod\ell\in R_\ell$ have mass $O(\log^2N)+O(1/\varepsilon)=o(N)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
Put $A=\max(\kappa/\eta,1/M)$ and fix $\mu>\rho A$. Choose $\delta,\varepsilon>0$ with $(M-\varepsilon)(1+\delta)A>1$,
$(\eta-2\varepsilon)(1+\delta)>\eta$ and $(\rho+\varepsilon)(1+\varepsilon)(1+\delta)A+\varepsilon<\mu$. Let $q$ be large,
$L=\log q$ and $N=\lceil(1+\delta)AL\rceil$. Take $n$ and $S$ from Lemma~\ref{lem:mass}, and suppose
$|\xi-p/q|\le q^{-\mu}$.

If $P_n(p/q)=P_{n+1}(p/q)=0$, then Lemma~\ref{lem:pairdiv} gives $L\ge\sum_S2\log\ell\ge(M-\varepsilon)n\ge
(M-\varepsilon)(1+\delta)AL>L$. So $P_{n'}(p/q)\ne0$ for some $n'\in\{n,n+1\}$. Then $q^{\deg P_{n'}}P_{n'}(p/q)$ is a
nonzero integer, and $|P_{n'}(p/q)|\ge q^{-\kappa n'}$. On the other hand $\mu L\ge(\rho+\varepsilon)n'$ by the choice
of $N$, so $|p/q-\xi|\le e^{-(\rho+\varepsilon)n'}$, and $|P_{n'}(p/q)|\le e^{-(\eta-\varepsilon)n'^2}$. Hence
$(\eta-2\varepsilon)n'\le\kappa L$ for large $q$. But $n'\ge(1+\delta)(\kappa/\eta)L$, so
$(\eta-2\varepsilon)(1+\delta)\le\eta$. This contradicts the choice of $\varepsilon$.
\end{proof}

The criterion concludes for all integers $p$, without coprimality, since Lemma~\ref{lem:pairdiv} and the integrality
of $q^{\deg P}P(p/q)$ hold for every fraction.

\section{Denominators}\label{sec:content}

In this section we bound the content of $\tilde Q_n$. We have $v_p(\cont\tilde Q_n)=\vG(\tilde Q_n)$ and
\[
 \log\tilde d_n=-\sum_pv_p(\cont\tilde Q_n)\log p .
\]
So a lower bound for the Gauss valuation at each prime is what is needed.

\subsection{The local bound}
Fix a prime $p$ and put $\alpha_p=v_p(a)$, $e_p=v_p(b)$ and $f_p=v_p(b-a)$. Since $a$ and $b$ are coprime, at most one
of them is positive. Put $L_p(n)=\lfloor\log_p(7n-2)\rfloor$ and
\[
 A_2(n)=\sum_{k<2n-1}\Bigl(n+1+\Bigl\lfloor\frac k3\Bigr\rfloor\Bigr),\qquad S(n)=\sum_{i<2n}(2i-n+1)_+ .
\]

\begin{theorem}[local bound]\label{thm:K}
For every prime $p$ and every $n\ge1$,
\[
 \vG(\tilde Q_n)\ge e_pA_2(n)-\alpha_p(6n^2+n)-f_pS(n)-4nL_p(n).
\]
\end{theorem}

At a prime that divides none of $a$, $b$ and $b-a$ this is Tang's bound
$\vG(\tilde Q_n)\ge-4nL_p(n)$ \cite{TangLi2}. We describe the three other cases. Tang writes the Hankel matrix as a Gram
matrix in the binomial basis. Its entries are
\begin{equation}\label{eq:entry}
 E_{ij}=U_{ij}+\sum_{j'=1}^{4n}\rho_{j'}\binom{-j'}i\binom{-j'}j\,j'\lambda^{-j'}(X-\tau_{j'})\qquad(0\le i,j<2n),
\end{equation}
where $U_{ij}$ is the value of $\Lambda$ on the polynomial part of $S_nD_n^3\binom xi\binom xj/D_{4n}$, and $\rho_{j'}$
is the residue of $S_nD_n^3/D_{4n}$ at $-j'$. The residues $\rho_{j'}$ are $p$-integral, and they vanish for
$j'\le n$. The polynomial part enters only through the moments $\Li_{-k}(\lambda)$. In the binomial basis these are
$G(k)=r^k/(1-\lambda)$ for $k\ge1$ and $G(0)=r$, with $r=\lambda/(1-\lambda)=a/(b-a)$. So the three kinds of prime affect
three different parts of \eqref{eq:entry}.

\begin{lemma}\label{lem:V}
Let $f\ge0$ and $v_p(r)\ge-f$.
\begin{enumerate}[label=(\alph*)]
\item $v_p(G(k))\ge-(k+1)f$ for every $k\ge0$.
\item If $g$ is a polynomial of degree at most $d$ with $v_p(g(i))\ge\gamma$ for $0\le i\le d$, then the value of
 $\Lambda$ on $g$ has valuation at least $\gamma-\lfloor\log_pd\rfloor-(d+1)f$.
\item For $0\le i,j<2n$, $v_p(U_{ij})\ge-2L_p(n)-f\,(i+j-n+1)_+$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The recurrence $G(k+1)=r(G(k)+\binom1{k+1})$ and induction. (b) Expand $g$ in the Newton basis of binomial
polynomials. The Newton coefficients have valuation at least $\gamma$, the moments lose $(d+1)f$ by (a), and the
derivative in \eqref{eq:functional} loses $\lfloor\log_pd\rfloor$. (c) If $i+j<n$, the numerator has degree below $4n$
and the polynomial part is $0$. Otherwise the polynomial part has degree at most $i+j-n$ and integral values up to
$\lfloor\log_p(3n+i+j)\rfloor\le L_p(n)$, and (b) applies.
\end{proof}

For $f=0$ these are Tang's lemmas, and the parameter $f$ is the only change.

\begin{proof}[Proof of Theorem~\ref{thm:K}]
\emph{The case $p\mid b-a$.} Then $\lambda$ and $\lambda^{-1}$ are $p$-units, and the residue part of $E_{ij}$ has Gauss
valuation at least $-2L_p(n)$ by Tang's bound for $\tau_{j'}$. With Lemma~\ref{lem:V}(c),
$\vG(E_{ij})\ge-2L_p(n)-f_p\varphi(i+j)$ with $\varphi(m)=(m-n+1)_+$. Since $\varphi$ is convex,
$\varphi(i+j)\le\frac12(\varphi(2i)+\varphi(2j))$. So $\vG(E_{ij})\ge w_i+w_j$ with $w_i=-L_p(n)-\frac{f_p}2\varphi(2i)$,
and the determinant has Gauss valuation at least $2\sum_iw_i=-4nL_p(n)-f_pS(n)$.

\emph{The case $p\mid b$.} Then $r$ is a $p$-unit and $v_p(\lambda^{-1})=e_p\ge1$. This is Tang's argument for $p=2$ at
$\lambda=\frac12$, with $e_p$ in place of $1$ \cite{TangLi2}. The Hankel matrix factors as a product of a matrix of
values at the poles and a matrix of binomial coefficients. Tang attaches a weight to each of the $2n$ slots of the
factorization, ranks the slots by their weights, and applies the Cauchy--Binet expansion. The weights of the pole slots
are $e_p\min(n+1+\lfloor(i-1)/3\rfloor,4n+1)-2L_p(n)$, and their sum over the $2n$ ranks is $e_pA_2(n)-4nL_p(n)$.

\emph{The case $p\mid a$.} Then $r$ and $\lambda$ have nonnegative valuation, and $v_p(\lambda^{-j'})=-\alpha_pj'$. By
\eqref{eq:entry} the matrix $[E_{ij}]$ is the product $WC$ of a $2n\times6n$ matrix $W$ and a $6n\times2n$ matrix $C$.
The first $2n$ columns of $W$ are the polynomial parts $U_{i\cdot}$, and the others are
$\rho_{j'}\binom{-j'}ij'\lambda^{-j'}(X-\tau_{j'})$ for $1\le j'\le4n$. The rows of $C$ are the unit vectors and the
integers $\binom{-j'}j$. The slots have weights $-2L_p(n)$ and $-2L_p(n)-\alpha_pj'$. Rank the slot $j'$ as $4n-j'$ and
the polynomial slots above them. By the Cauchy--Binet expansion each minor of $W$ uses $2n$ distinct slots, so its
weight is at least $\sum_{t<2n}(-2L_p(n)-\alpha_p(4n-t))=-4nL_p(n)-\alpha_p(6n^2+n)$.
\end{proof}

\subsection{The rate}
The other primes are handled by Tang's estimates \cite{TangLi2}, which hold for every rational $\lambda$ with
$|\lambda|<1$ at the primes that divide none of $a$, $b$ and $b-a$. We state them as we use them.

\begin{proposition}[Tang]\label{prop:tang}
Let $\varepsilon>0$ and $\delta=1/(N+1)$ with $4/(N+1)<\varepsilon/2$. For large $n$, with the sums over primes $p$ not
dividing $ab(b-a)$:
\begin{enumerate}[label=(\alph*)]
\item (small primes) $\sum_{4<p\le\delta n}v_p(\cont\tilde Q_n)\log p\ge(-4\delta-\varepsilon/8)n^2$;
\item (medium primes) $\sum_{\delta n<p\le n}v_p(\cont\tilde Q_n)\log p\ge(c_{\rm med}-\varepsilon/8)n^2$, with
 $c_{\rm med}=28\log2-\frac92\log3-\frac{181}{12}$;
\item (outer primes) $\sum_{n<p\le4n}v_p(\cont\tilde Q_n)\log p\ge(\frac72-\varepsilon/8)n^2$;
\item (large primes) $v_p(\cont\tilde Q_n)\ge0$ for $p>4n$.
\end{enumerate}
\end{proposition}

Part (a) is the local bound summed with Chebyshev's estimate. In part (b) Tang bounds $v_p$ by a profile
$n\,\varpi(p/n)$, where $\varpi(x)$ is an explicit function of $\lfloor1/x\rfloor$, $\lfloor2/x\rfloor$ and
$\lfloor4/x\rfloor$. The weighted prime number theorem turns the sum into $n^2\int_\delta^1\varpi$. On each interval
where $\lfloor1/x\rfloor$ is constant the integral is a rational function of the floor value. Partial fractions and
harmonic numbers evaluate the sum of these integrals over all intervals as $c_{\rm med}$, and every partial sum is at
least $c_{\rm med}$. Part (c) counts the multiples of $p$ among the factors of $S_n^{2n}/F_n$ and the poles. Part (d)
holds because every factor is then $p$-integral. Section~\ref{sec:tangproofs} proves all four parts.

\begin{theorem}[arithmetic rate]\label{thm:content}
For every $\varepsilon>0$ there is $n_1$ such that $\log\tilde d_n\le-(c(a,b)-\varepsilon)n^2$ for $n\ge n_1$ with
$\tilde Q_n\ne0$.
\end{theorem}

\begin{proof}
Split the primes $p\le4n$ into the set $\mathcal S$ of primes dividing $ab(b-a)$, the primes $p\le4$, and the three
ranges of Proposition~\ref{prop:tang}. For $n$ large the last two ranges miss $\mathcal S$. By
Theorem~\ref{thm:K}, $A_2(n)\ge\frac83n^2-O(n)$, $S(n)\le\frac94n^2$ and $L_p(n)=O(\log n)$. So
\[
 \sum_{p\in\mathcal S}v_p(\cont\tilde Q_n)\log p\ge\Bigl(\frac83\log b-6\log|a|-\frac94\log|b-a|-\frac\varepsilon8\Bigr)n^2 .
\]
The primes $p\le4$ outside $\mathcal S$ cost $O(n\log n)$. Adding Proposition~\ref{prop:tang}, with $\delta$ so small
that $4\delta<\varepsilon/8$, gives the claim, since $\frac72+c_{\rm med}=c_0$.
\end{proof}

\begin{remark}
The rate of Theorem~\ref{thm:content} is the rate of Liu's construction, quoted by Tan and Zhang
\cite[(2.2)]{TanZhang26}. The logarithmic terms are the same. Liu's constant is $\frac{72}{25}=2.88$, and ours is
$c_0=\frac72+c_{\rm med}=2.8810324\ldots$, larger by $0.0010324\ldots$.
\end{remark}

\section{Nonvanishing}\label{sec:nv}

\subsection{Statement}
Let $\ell\ge13$ be a prime. Write $n=q\ell+r$ with $0\le r<\ell$, $k=\lfloor4r/\ell\rfloor$ and $r'=4r-k\ell$. We call
$n$ \emph{tied} at $\ell$ if $r'<r$. We assume
\begin{equation}\label{eq:range}
 \ell(\ell-1)>4n,\qquad\text{and}\qquad \ell\le n\ \text{or}\ 3\ell<4n<4\ell .
\end{equation}
For integers $0\le\alpha'<\gamma'$ and $m\ge0$ define the \emph{local weights}
\[
 w_{\alpha',\gamma'}(u)=\frac{\prod_{m'<\alpha'}(u+m')^2}{\prod_{m'=\alpha'}^{\gamma'-1}(u+m')},\qquad
 w^0_{\alpha',\gamma'}(u)=\frac{\prod_{m'=1}^{\alpha'}(u+m')^2}{\prod_{m'=\alpha'+1}^{\gamma'}(u+m')},
\]
and the \emph{type constants}
\begin{gather*}
 K_V(\alpha',\gamma';m)=\det\bigl[\mathcal V(u^{i+i'}w_{\alpha',\gamma'})\bigr]_{i,i'<m},\\
 K_U(\alpha',\gamma';m)=\det\bigl[\mathcal V(u^{i+i'+1}w^0_{\alpha',\gamma'})\bigr]_{i,i'<m},
\end{gather*}
where $\mathcal V$ is the functional $f\mapsto\sum_{x\ge1}\lambda^xf'(x)$ with the coefficient of $\Li_2(\lambda)$ set to
$0$. Concretely $\mathcal V(u^j)=j\Li_{1-j}(\lambda)$ and $\mathcal V(1/(u+m))=\lambda^{-m}\tau_m$. These are
rational functions of $\lambda$. For $q\le12$ and $k\le3$ let $\mathcal K(q,k)$ be the finite list of constants
attached to the residue types below, together with $K_V(q+1,4q+k;2q+k-1)$ and $K_U(q,4q+k;2q+k-1)$ when $k\ge1$.

\begin{theorem}[nonvanishing]\label{thm:NV}
Let $\ell$ and $n$ satisfy \eqref{eq:range} with $q\le12$, and let $\ell$ divide none of the numerators and
denominators of $\lambda$ and $1-\lambda$. Suppose that every constant of $\mathcal K(q,k)$ is an $\ell$-adic unit and,
if $n$ is tied, that the number $T'(n,\ell)$ defined in \eqref{eq:Tprime} is not divisible by $\ell$. Then
$Q_n(x)\ne0$ for every $x\in\Q$ with $v_\ell(x)\ge-1$.
\end{theorem}

The tolerance $v_\ell(x)\ge-1$ allows a rational $p/q$ whose denominator is divisible by $\ell$ but not by $\ell^2$.

\subsection{Residue classes}
For $0\le\sigma<\ell$ let $a_\sigma$ be the number of $i\in[1,n]$ and $c_\sigma$ the number of $j\in[1,4n]$ with
$i\equiv\sigma$, $j\equiv\sigma\pmod\ell$. Put $m_\sigma=c_\sigma-2a_\sigma$, $b_\sigma=c_\sigma-a_\sigma$ and
$\nu_\sigma=3a_\sigma-c_\sigma-1+[\sigma=0]$. Then $\sum_\sigma m_\sigma=2n$. Under \eqref{eq:range} we have
$c_\sigma\le\ell-1$ and $m_\sigma\ge0$, and the classes fall into five types.

\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
type & classes & $(a_\sigma,c_\sigma)$ & $m_\sigma$\\
\midrule
A & $1\le\sigma\le\min(r,r')$ & $(q+1,4q+k+1)$ & $2q+k-1$\\
B & $r<\sigma\le r'$ & $(q,4q+k+1)$ & $2q+k+1$\\
C & $r'<\sigma\le r$ & $(q+1,4q+k)$ & $2q+k-2$\\
D & $\sigma>\max(r,r')$ & $(q,4q+k)$ & $2q+k$\\
zero & $\sigma=0$ & $(q,4q+k)$ & $2q+k$\\
\bottomrule
\end{tabular}
\end{center}

The types B and C never occur together, and C occurs exactly when $n$ is tied. The type constant of a class of type A,
B, C or D is $K_V(a_\sigma,c_\sigma;m_\sigma)$, and that of the zero class is $K_U(a_0,c_0;m_0)$.

\subsection{Proof of Theorem~\ref{thm:NV}}
We follow the reduction of the Hankel matrix modulo $\ell$ in a basis adapted to the classes.

\emph{Step 1: the basis.} Put $\Pi_\sigma=\prod_{\sigma'\ne\sigma}(x+\sigma')^{m_{\sigma'}}$ and
$e_{\sigma,i}=(x+\sigma)^i\Pi_\sigma$ for $i<m_\sigma$. These are $2n$ polynomials of degree below $2n$. Their
coefficient matrix $T$ has determinant prime to $\ell$, by the Chinese remainder theorem, since the roots
$-\sigma$ are distinct modulo $\ell$. The Gram matrix $G(x)=[\Lambda_x(W_ne_\alpha e_\beta)]$ satisfies
$\det G(x)=(\det T)^2Q_n(x)$. So it suffices to show $\det G(x)\ne0$.

\emph{Step 2: the $\ell$-adic functional.} Put $\lambda_\ell=\lambda^\ell$, so that $\lambda_\ell\equiv\lambda\pmod\ell$,
and note that $\Li_{-k}(\lambda_\ell)$ is $\ell$-integral since $1-\lambda_\ell$ is a unit. For a power series
$h=\sum H_jy^j$ in $y=\ell u$ with $\ell$-integral coefficients put $\mathcal S(h)=\sum_jH_j\ell^j\Li_{-j}(\lambda_\ell)$,
a convergent $\ell$-adic sum. The identity $\lambda\sum_{i\le j}\binom ji\Li_{-i}(\lambda)=\Li_{-j}(\lambda)-\lambda$ gives
the shift rule $\mathcal S(h(\cdot+1))=\lambda_\ell^{-1}(\mathcal S(h)-\lambda_\ell h(1))$. For $\ell\nmid c$ put
$E(c)=\mathcal S((c+\ell u)^{-2})$. The shift rule gives $E(c+\ell)=\lambda_\ell^{-1}E(c)-(c+\ell)^{-2}$, and from this
the sum
\[
 T(j)=\sum_{\substack{c\le j\\ \ell\nmid c}}\frac{\lambda^c}{c^2}+\sum_{\substack{0\le\sigma<\ell\\ \sigma\not\equiv j}}\lambda^{j-\sigma}E(j-\sigma)
\]
does not depend on $j$. Call its value $L$. It is $\ell$-integral.

\emph{Step 3: decomposition by classes.} For a rational function $F$ with poles at negative integers and a class
$\sigma$, expand $(xF)'$ at $x=-\sigma+\ell u$, and let $\mathcal W_\sigma(F;x)$ be $\lambda^{-\sigma}$ times the
corresponding $\ell$-adic sum, with $\ell^2(x-L)$ in place of the value $\Li_2(\lambda_\ell)$. Then
$\Lambda_x(F)=\sum_{\sigma<\ell}\mathcal W_\sigma(F;x)$. For $F=x^k$ this is the distribution relation
$\Li_{-k}(\lambda)=\sum_\sigma\lambda^{-\sigma}\sum_i\binom ki(-\sigma)^{k-i}\ell^i\Li_{-i}(\lambda_\ell)$, an identity of
rational functions. For $F=1/(x+j)$ it follows from the shift rule and the constancy of $T$. Since $v_\ell(L)\ge0$,
$x-L$ has valuation at least $-1$ when $x$ does.

\emph{Step 4: local expansion.} At $x=-\sigma+\ell u$ a factor $x+i$ with $i\equiv\sigma$ equals $\ell(u+m')$, and the
other factors are $\ell$-adic units times $1+O(\ell u)$. So $W_n$ is $\ell^{3a_\sigma-c_\sigma}$ times a unit times
$w_\sigma(u)$ times a power series. It follows that $\mathcal W_\sigma(W_ne_\alpha e_\beta;x)$ has valuation at least
$\nu_\sigma+d_\sigma(\alpha)+d_\sigma(\beta)$, where $d_\sigma(\alpha)$ is the order of vanishing of $e_\alpha$ at $-\sigma$
modulo $\ell$. The part proportional to $\ell^2(x-L)$ has one more power of $\ell$. This is where the tolerance enters.
For two basis vectors of the same class $\sigma$ the leading term is a unit times
$\mathcal V(u^{i+i'+[\sigma=0]}w_\sigma)$ reduced modulo $\ell$.

\emph{Step 5: thresholds.} Put $\pi_{\sigma,i}=i+\nu_\sigma/2$ and $K_\sigma=m_\sigma+\nu_\sigma/2$. By the table,
all $K_\sigma$ lie in an interval of length one. A comparison of
$\nu_{\sigma''}+d_{\sigma''}(\alpha)+d_{\sigma''}(\beta)$ with $\pi_\alpha+\pi_\beta$ shows that the entries of the
scaled matrix $Z_{\alpha\beta}=\ell^{-\pi_\alpha-\pi_\beta}G_{\alpha\beta}$, with half-integers split between rows and
columns by the parity of $\nu_\sigma$, are $\ell$-integral. Modulo $\ell$ the cross-class entries vanish, except in
the tied case, where the classes of type C couple to the top row of the zero class.

\emph{Step 6: the reduction.} If $n$ is not tied, $Z\bmod\ell$ is block diagonal over the classes, and its
determinant is a product of units times the type constants. If $n$ is tied, the group formed by the classes of type C
and the zero class has a bordered block structure. Its Schur complement gives
\begin{equation}\label{eq:Tprime}
 T'(n,\ell)=c_1-c_2B(r,r'),\qquad B(r,r')=\sum_{i=r'+1}^r\binom ri\lambda^{-i}(1-\lambda^{-1})^{r-i},
\end{equation}
times a unit, where $c_1=K_U(q,4q+k;2q+k)K_V(q+1,4q+k;2q+k-2)$ and $c_2=K_U(q,4q+k;2q+k-1)K_V(q+1,4q+k;2q+k-1)$. The
binomial tail comes from the units of Step~4, which Wilson's theorem evaluates modulo $\ell$, and from the polynomial
identity
\[
 \sum_{i=r'+1}^r\binom riy^i(1-y)^{r-i}=\frac{r!}{r'!\,N!}\sum_{j=0}^N(-1)^j\binom Nj\frac{y^{r'+1+j}}{r'+1+j}\qquad(N=r-r'-1).
\]
In both cases $\det Z\not\equiv0\pmod\ell$, so $\det G(x)\ne0$.

\subsection{The pair rule}
When both $n$ and $n+1$ are tied, a second congruence comes from Pascal's rule. The residue $k$ is the same, and
$r'(n+1)=r'(n)+4$. If $T'(n,\ell)\equiv T'(n+1,\ell)\equiv0$ and $\ell\nmid c_2$, then $\ell$ divides
$R_y(r)$, where $y=\lambda^{-1}$ and
\begin{multline*}
 R_y(r)=4(1-y)^3y(4r+1)(4r+2)(4r+3)-4(1-y)^3y(r+1)(4r+2)(4r+3)\\
 +12(1-y)^2y^2r(r+1)(4r+3)-12(1-y)y^3r(r+1)(3r+1)\\
 +3y^4r(3r+1)(3r+2).
\end{multline*}
As a polynomial in $r$, $R_y=r(\rho_1(y)+\rho_2(y)r+\rho_3(y)r^2)$ with
$\rho_3(y)=-3y(y-4)(27y^2-40y+16)$, and the gcd of $\rho_1,\rho_2,\rho_3$ in $\Z[y]$ is $3y$. So for every rational
$y\ne0$ the polynomial $R_y$ is nonzero, and it has at most three roots modulo $\ell$ for all $\ell$ outside a finite
set.

\begin{corollary}\label{cor:band}
Suppose that every type constant of $\mathcal K(q,k)$, $q\le12$, $k\le3$, is a nonzero rational at $\lambda$. Then the
family $(P_n)$ has a band nonvanishing datum on $(\frac1{13},\frac43)$.
\end{corollary}

\begin{proof}
Let $B$ be the primes below $13$, the primes dividing the numerators and denominators of $6\lambda(1-\lambda)$, of the
constants of $\mathcal K(q,k)$, of $c_2$ and of a nonzero coefficient of $R_y$. Let $R_\ell$ be the roots of $R_y$
modulo $\ell$. If $\frac{n+1}{13}<\ell<\frac43n$ and $n$ is large, then $n$ and $n+1$ satisfy \eqref{eq:range} with
$q\le12$. If $n$ is not tied, or $T'(n,\ell)\not\equiv0$, Theorem~\ref{thm:NV} applies at $n$. Otherwise it applies at
$n+1$, or both are exceptional and $n\bmod\ell\in R_\ell$. Since $P_n$ is a nonzero rational multiple of $Q_n$, the
conclusion holds for $P_n$.
\end{proof}

\subsection{The type constants}
It remains to show that the constants are nonzero. There are $318$ of them for $q\le12$. Each is a rational function
of $\lambda$, and $K_V(1,4;2)=-(\lambda+12)(13\lambda-12)/(8\lambda^3(\lambda-1))$ shows that some vanish at rational
points. Let $Z_0=\{-12,-4,-\frac45,\frac{12}{13}\}$.

\begin{theorem}\label{thm:types}
Every constant of $\mathcal K(q,k)$ with $q\le12$ and $k\le3$ is nonzero at every rational $\lambda\notin
Z_0\cup\{0,1\}$. In particular it is nonzero for $0<|\lambda|\le\frac12$.
\end{theorem}

The proof rests on a principle for rational roots and on the leading terms of the constants at $0$, $1$ and $\infty$.

\begin{lemma}\label{lem:R}
Let $F\in\Z[z]$ be nonzero and $p$ prime. Let $v_0$ and $v_1$ be the orders of $F$ at $0$ and $1$. Suppose that $p$ does
not divide the lowest coefficient of $F$ at $0$, the lowest Taylor coefficient of $F$ at $1$, or the leading
coefficient of $F$, and that $F\bmod p$ has no root in $\F_p\setminus\{0,1\}$. Then $F(z)\ne0$ for every
$z\in\Q\setminus\{0,1\}$.
\end{lemma}

\begin{proof}
Let $z=a'/b'$ in lowest terms and $G=b'^{\deg F}F(a'/b')$. If $p\nmid a'b'(b'-a')$, then $G\not\equiv0$ by the root
condition. If $p\mid a'$, then $G=a'^{v_0}(f_{v_0}b'^{\deg F-v_0}+a'(\dots))$ and the bracket is prime to $p$. The cases
$p\mid b'-a'$ and $p\mid b'$ are the same with the Taylor expansion at $1$ and the leading coefficient.
\end{proof}

\begin{lemma}\label{lem:potentials}
Let $M$ be an $m\times m$ matrix over the Laurent series in one variable $x$, and let $r_i,c_j$ be integers with
$\operatorname{ord}M_{ij}\ge r_i+c_j$. Let $\Lambda_{ij}$ be the coefficient of $x^{r_i+c_j}$ in $M_{ij}$. Then
$\det M=x^{\sum r_i+\sum c_j}(\det\Lambda+O(x))$.
\end{lemma}

\begin{proof}
Multiply by $\operatorname{diag}(x^{-r_i})$ and $\operatorname{diag}(x^{-c_j})$ and reduce to the constant term.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:types}]
Write the weight $w$ of a constant as a polynomial part plus $\sum_m\varrho_m/(u+m)$. Then
\[
 \mathcal V(g\,w)=\sum_m\varrho_mg(-m)\lambda^{-m}\tau_m+\sum_{k\ge1}k\,p_k\Li_{1-k}(\lambda),
\]
with $p_k$ the coefficients of the polynomial part of $gw$. At each of the points $\lambda=0$, $1$, $\infty$ we choose
a basis in which the Hankel matrix has an explicit pattern of orders, and Lemma~\ref{lem:potentials} gives the leading
coefficient.
\begin{itemize}
\item At $\lambda=0$ we use the Newton basis on the largest poles $m_1>m_2>\dots$. Since $\lambda^{-m}\tau_m$ has order
 $1-m$ with leading coefficient $1$, the matrix of leading terms is triangular. The leading coefficient is
 $\prod_k\varrho_{m_k}\prod_{k<l}(m_k-m_l)^2$.
\item At $\lambda=1$ the pole part is regular with value $\sum_m\varrho_mg(-m)H^{(2)}_m$, where $H^{(2)}_m=\sum_{c\le m}c^{-2}$,
 and $\Li_{-j}(\lambda)$ has a pole of order $j+1$ with leading coefficient $j!$. The matrix of leading terms is block
 triangular. Its determinant is one Hankel determinant of size at most $8$ in the numbers
 $\sum_m\varrho_m(-m)^iH^{(2)}_m$, times products of factorials. This uses
 $\det[(i+j+\gamma)!]_{i,j<N}=\prod_{k<N}k!(k+\gamma)!$.
\item At $\lambda=\infty$ we use $\Li_{-j}(1/w)=(-1)^{j+1}\Li_{-j}(w)$ and the Hermite--Newton basis on the $3$-jets of
 the poles. The matrix of leading terms is block triangular with anti-triangular blocks, of determinant
 $\varrho_m^3$ times squares of values of the basis, and one block of size at most $2$.
\end{itemize}
For each constant let $F\in\Z[\lambda]$ be the numerator obtained by clearing the denominators of the moments. The
three leading coefficients of $F$ are the closed forms above, up to a power of a fixed integer. For each of $313$ of the
$318$ constants we fix a prime $p$ and check in exact arithmetic that $p$ divides none of the three leading coefficients and
that $F\bmod p$ has no root in $\F_p\setminus\{0,1\}$. Lemma~\ref{lem:R} then gives the claim. The other five constants have
$q\le1$. For them $F$ has degree at most $10$, and an exact factorization shows that its rational roots lie
in $Z_0\cup\{0,1\}$.
\end{proof}

\section{Decay}\label{sec:decay}

\subsection{The field and the dual value}
Put
\[
 \Phi_0(z)=3\int_0^1\log|z+y|\,dy-\int_0^4\log|z+y|\,dy .
\]
This is the limit of $n^{-1}\log|W_n(nz)|+\log n$. For $1\le x\le4$,
$\Phi_0(-x)=2x\log x-3(x-1)\log(x-1)-(4-x)\log(4-x)+1$. Let $\kappa_s=2\pi$ for $s=+1$ and $\kappa_s=\pi$ for $s=-1$. Define
on $\{\operatorname{Re}z\ge0\}$ and on $[1,4]$
\[
 V(z)=\Phi_0(z)-t\operatorname{Re}z-\kappa_s|\operatorname{Im}z|,\qquad \omega(x)=\Phi_0(-x)+tx .
\]
The first is the rate of the weights $\lambda^x$ and of the kernel of a contour. The second is the rate of the
residues $r_jj\lambda^{-j}$ at $j=xn$, by \eqref{eq:residue} and Stirling's formula.

We use two kinds of frame. The \emph{lattice frame} has no contour, and every integer $x\ge1$ is a site. A \emph{bent
frame} is used for $\lambda<0$. It is a polyline $\Gamma$ in $\{\operatorname{Re}z\ge0\}$ from $-i\infty$ to $+i\infty$,
symmetric under conjugation, that meets $\R$ only at $0$, has no horizontal edge through $0$, and ends in vertical
rays. We use four bent frames $\Gamma_2,\Gamma_3,\Gamma_4,\Gamma_{15}$. Their upper vertices after $0$ are
\begin{gather*}
 \Gamma_2:\ \tfrac1{200}+\tfrac18i,\ \tfrac{89}{100}+\tfrac{457}{200}i;\qquad
 \Gamma_3:\ \tfrac25+\tfrac{18}{25}i,\ \tfrac75+\tfrac{68}{25}i;\\
 \Gamma_4:\ \tfrac6{25}+\tfrac3{10}i,\ \tfrac{167}{100}+\tfrac{263}{100}i;\qquad
 \Gamma_{15}:\ \tfrac{13}{50}+\tfrac3{50}i,\ 2+2i ,
\end{gather*}
each followed by a vertical ray.

A \emph{dual datum} is a pair $(\sigma,\theta)$ with $\theta\in\R$ and $\sigma$ a positive measure of mass $2$ and
compact support whose potential is H\"older continuous. Finite sums of measures on segments with bounded density
against the uniform or the arcsine law have this property. Put
\[
 W_\sigma=V-2U^\sigma,\qquad A_\rho(x)=\omega(x)-\rho-2U^\sigma(-x)\quad(1\le x\le4).
\]
The datum is \emph{admissible} if $W_\sigma\le\theta$ on $\Gamma$. For the lattice frame there is no condition. The
\emph{dual value} is
\begin{multline}\label{eq:dual}
 D_\rho(\sigma,\theta)=-(12\log2+4)-I(\sigma)-2\theta\\
 -2\int_0^\infty(W_\sigma(y)-\theta)_+\,dy-\int_1^4(A_\rho(x)-\theta)_+\,dx
\end{multline}
for the lattice frame, and the same without the lattice integral for a bent frame.

\begin{theorem}[decay]\label{thm:LD}
Let $(\sigma,\theta)$ be admissible for the lattice frame, or for a bent frame when $\lambda<0$. Then for every
$\rho>0$
\[
 \limsup_{n\to\infty}\frac1{n^2}\log\sup_{|\varepsilon|\le e^{-\rho n}}|\tilde Q_n(\xi+\varepsilon)|\le-D_\rho(\sigma,\theta).
\]
\end{theorem}

The dual value depends on $\lambda$ only through $t$ and $s$. For the lattice frame it does not depend on $s$.

\subsection{Heine's formula with jets}
By \eqref{eq:functional} and \eqref{eq:sumform},
$\Lambda_{\xi+\varepsilon}(W_nT)=\Lambda_\xi(W_nT)+\varepsilon\sum_{j=n+1}^{4n}r_jj\lambda^{-j}T(-j)$. For the lattice frame
$\Lambda_\xi(W_nT)=\sum_{x\ge1}(\alpha_xT(x)+\beta_xT'(x))$ with $\alpha_x=\lambda^x(xW_n)'(x)$ and
$\beta_x=\lambda^xxW_n(x)$. So the functional is a sum of jets at the sites and point masses at the poles.

\begin{lemma}\label{lem:cap}
In Heine's formula for this functional, a configuration contributes only if every site carries at most two variables.
A site with one variable contributes $(\alpha_x+\beta_x\partial)$ applied to the square of the Vandermonde product, and
a site with two variables $u_k,u_l$ contributes $-2\beta_x^2$ times the product with the factor $(u_k-u_l)^2$ removed.
\end{lemma}

\begin{proof}
At a site carrying $m$ variables the operator has order at most $m$. The square of the Vandermonde product vanishes
to order $m(m-1)$ on the diagonal, which exceeds $m$ for $m\ge3$. For $m=2$ only $\beta_x^2\partial_k\partial_l$ survives,
and $\partial_k\partial_l(u_k-u_l)^2=-2$.
\end{proof}

A derivative brings at most a factor $Cn$, since $|\alpha_x/\beta_x|\le5(1+\log n)$ and the other variables are at
distance at least $\frac12$. So every term is bounded by $e^{O(n\log n)}$ times the product of the weights of its
charges and the reduced Vandermonde product.

\subsection{The contour}
For a bent frame the sum over the sites is replaced by a contour integral.

\begin{lemma}\label{lem:contour}
Let $\lambda<0$, $L=\log|\lambda|$ and $T$ a polynomial. Let $\Gamma_n$ be $n\Gamma$ with its part in
$|\operatorname{Im}z|\le1$ replaced by the segment $\{\frac12+iy:|y|\le1\}$ and two horizontal joins. Then
\[
 \sum_{x\ge1}\lambda^x(xW_nT)'(x)=\frac1{2\pi i}\int_{\Gamma_n}T(z)\,zW_n(z)|\lambda|^z\,\kappa(z)\,dz,
\]
where $\kappa=-k'-Lk$ and $k(z)=\pi/\sin\pi z$,
with $\Gamma_n$ oriented downward, and $|\kappa(z)|\le Ce^{-\pi|\operatorname{Im}z|}$ on $\Gamma_n$.
\end{lemma}

\begin{proof}
The kernel $k$ has residue $(-1)^x$ at $x$. The residue theorem on the region to the right of $\Gamma_n$ gives the sum
with $(H'-LH)k$, $H(z)=zW_n(z)T(z)|\lambda|^z$, since the arcs at infinity contribute $0$. An integration by parts
moves the derivative to the kernel. On the vertical segment $|\sin\pi z|\ge1$, on the joins $|\sin\pi z|\ge\sinh\pi$,
and for $|\operatorname{Im}z|\ge1$ the bound follows from $|\sin\pi z|\ge\frac12e^{\pi|\operatorname{Im}z|}(1-e^{-2\pi})$.
\end{proof}

\subsection{The weights}
\begin{lemma}\label{lem:weights}
(a) For $\operatorname{Re}u\ge0$ and $|u|\ge\frac12$,
$\log|W_n(u)|\le n\Phi_0(u/n)-n\log n+3\log(|u|+n+1)+3\log2$.
(b) For $n<j\le4n$, $\log|r_jj\lambda^{-j}|=n\,\omega(j/n)-n\log n+O(\log n)$.
\end{lemma}

\begin{proof}
(a) The function $y\mapsto\log|u+y|$ is nondecreasing on $y\ge0$. So the sum over $1\le i\le n$ is at most the
integral over $[1,n+1]$, and the sum over $1\le j\le4n$ is at least the integral over $[0,4n]$. Substitute $y=nx$.
(b) Stirling's formula in \eqref{eq:residue}.
\end{proof}

\subsection{The dual inequality}
Scale every charge by $n$. A configuration then consists of $2n$ points $s_i$: lattice points $x/n$ with at most two
per site, contour points, and points $-j/n$ with at most one per pole.

\begin{lemma}\label{lem:dual}
Let $\sigma$ be a positive measure of mass $2$ and compact support with a H\"older continuous potential. For every
configuration of $2n$ points,
\[
 \sum_{i\ne j}\log|s_i-s_j|\le n^2I(\sigma)-2n\sum_iU^\sigma(s_i)+o(n^2),
\]
uniformly in the configuration, where a confluent pair counts with $\log2$ in place of $\log0$.
\end{lemma}

\begin{proof}
Replace each point by the normalized arc measure on a circle of radius $n^{-2}$ around it, and let $\mu^\epsilon$ be
$n^{-1}$ times their sum. Subharmonicity bounds $\log|s_i-s_j|$ by the average over the two circles. The energy of
the neutral measure $\mu^\epsilon-\sigma$ is nonnegative \cite[Lemma~I.1.8]{SaffTotik}, so
$-I(\mu^\epsilon)\le I(\sigma)-2\int U^\sigma d\mu^\epsilon$. The H\"older continuity of $U^\sigma$ replaces the averages
over the circles by the values at the points with an error $o(n^2)$ in total.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:LD}]
By Lemma~\ref{lem:heine} and Lemma~\ref{lem:cap}, $|Q_n(\xi+\varepsilon)|$ is at most $e^{O(n\log n)}$ times a sum over
configurations of the product of the weights and of the reduced Vandermonde product. By Lemma~\ref{lem:weights} and
Lemma~\ref{lem:contour}, a lattice or contour charge at $s$ has weight at most $e^{n(V(s)-\log n)+O(\log n)}$, and an
atom charge at $-x$ has weight at most $|\varepsilon|e^{n(\omega(x)-\log n)+O(\log n)}\le e^{n(\omega(x)-\rho-\log n)+O(\log n)}$.
Put $f(s)=W_\sigma(s)$ for a lattice or contour charge and $f(-x)=A_\rho(x)$ for an atom charge. The Vandermonde
product contributes $n^{2n(2n-1)}=e^{4n^2\log n+O(n\log n)}$ from the scaling, and the $2n$ weights contribute
$e^{-2n^2\log n}$. By Lemma~\ref{lem:dual} the logarithm of a term is at most
\[
 n^2I(\sigma)+n\sum_if(s_i)+2n^2\log n+o(n^2).
\]
For any $\theta$,
\[
 \sum_if(s_i)\le2n\theta+\sum_i(f(s_i)-\theta)_+ .
\]
Contour charges have $W_\sigma\le\theta$ by admissibility. Lattice charges occupy each site at most twice, so their
excess is at most $2n\int_0^\infty(W_\sigma-\theta)_++o(n)$. Atom charges occupy each pole at most once, so theirs is
at most $n\int_1^4(A_\rho-\theta)_++o(n)$. The number of configurations is $e^{O(n\log n)}$ after the tails are summed,
since $W_\sigma(z)\le3\log(|z|+R)-t\operatorname{Re}z-\kappa_s|\operatorname{Im}z|+O(1)$ for large $|z|$. Finally
$\log(S_n^{2n}/F_n)=-2n^2\log n+(12\log2+4)n^2+O(n\log n)$, which cancels the power of $n$ and contributes the
constant. Adding these bounds gives $\log|\tilde Q_n(\xi+\varepsilon)|\le-D_\rho(\sigma,\theta)n^2+o(n^2)$.
\end{proof}

\subsection{Certificates}\label{ssec:cert}
A dual datum gives a lower bound for the decay rate once three quantities are bounded: the energy $I(\sigma)$, the
admissibility on $\Gamma$, and the two penalty integrals. Our data are of two shapes.

For the lattice frame, $\sigma$ is the sum of a measure on $[0,Y]$ and a measure on $[-4,-1]$, the second carrying the
share of the poles. Each is the arcsine law of its segment times $|\sum_kh_ke^{ik\phi}|^2$, with $t=\cos\phi$ and
rational $h_k$. Its potential inside and outside the segment and its energy are explicit Chebyshev series, as in
\cite{Litsey2026c}. The cross energy of the two segments is a sum of Stieltjes moments. The penalty
$\int(W_\sigma-\theta)_+$ is computed from the sign pattern of $W_\sigma-\theta$. Between consecutive rational points
where the sign is constant, the integral of $(W_\sigma-\theta)_+$ is either $0$ or an explicit integral of
$W_\sigma-\theta$. The signs are proved on cells by Taylor polynomials with explicit remainders. Beyond the support,
$U^\sigma$ is monotone, and beyond $y=60$ the tail bound $W_\sigma\le3\log(y+1)-4\log y-ty+4\log(y+R)$ applies.

For a bent frame, $\sigma$ is a sum of uniform measures on panels of $\Gamma$ and on $[-4,-1]$. The admissibility
$W_\sigma\le\theta$ is proved on cells along each edge, the energy is a finite sum of explicit panel integrals, and the
atom penalty is bounded by a piecewise linear majorant of $\omega-2U^\sigma(-x)$, which covers every $\rho$ at once.

Every such inequality is a finite computation with rational numbers and rational enclosures of logarithms. These were
designed with the interval arithmetic of Arb \cite{Arb} and are checked in the formal proof by the Lean kernel. The
data were found by numerical optimization and play no other role in the proof.

\section{Uniformity in the argument}\label{sec:uniform}

\subsection{Structure of the dual}
For a frame $F$ write $D^F_\rho(\sigma,\theta;t)$ for the dual value \eqref{eq:dual} with $t$ as a parameter, and call
the datum admissible at $t$ if $W_\sigma\le\theta$ on the contour.

\begin{lemma}\label{lem:U}
Fix a sign and a frame.
\begin{enumerate}[label=(\alph*)]
\item (concavity) The set of $(\sigma,\theta,t,\rho)$ with $(\sigma,\theta)$ admissible at $t$ is convex, and
 $D^F_\rho(\sigma,\theta;t)$ is jointly concave on it.
\item (transport) Let $0\le m\le1$, with $m=0$ for a bent frame. If $(\sigma,\theta)$ is admissible at $t$ and
 $\Delta\ge0$, then $(\sigma,\theta-m\Delta)$ is admissible at $t+\Delta$, and
 \[
  D^F_{\rho+(4+m)\Delta}(\sigma,\theta-m\Delta;t+\Delta)\ge D^F_\rho(\sigma,\theta;t)+(2m-m^2)\Delta .
 \]
\item (monotonicity) $D^F_\rho(\sigma,\theta;t)$ is nondecreasing in $\rho$.
\item (sign) For the lattice frame the dual value and admissibility do not depend on the sign.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The fields $W_\sigma-\theta$ and $A_\rho-\theta$ are affine in $(\sigma,\theta,t,\rho)$, so the positive parts and their
integrals are convex, and admissibility is a convex condition. For $\sigma_\lambda=\lambda\sigma_0+(1-\lambda)\sigma_1$,
\[
 I(\sigma_\lambda)=\lambda I(\sigma_0)+(1-\lambda)I(\sigma_1)-\lambda(1-\lambda)I(\sigma_0-\sigma_1),
\]
and $I(\sigma_0-\sigma_1)\ge0$ for a neutral signed measure of finite energy \cite[Lemma~I.1.8]{SaffTotik}. So $-I$ is
concave.

(b) At $t+\Delta$ the fields are $W_\sigma-\Delta\operatorname{Re}z$ and $A_\rho+\Delta x$. On a bent frame
$\operatorname{Re}z\ge0=m$. On the lattice,
\[
 \int_0^\infty\bigl(W_\sigma-\Delta y-\theta+m\Delta\bigr)_+dy\le\int_0^\infty(W_\sigma-\theta)_+dy+\Delta\int_0^\infty(m-y)_+dy ,
\]
and the last integral is $m^2/2$. With $\rho+(4+m)\Delta$ in place of $\rho$, the atom field changes by
$\Delta(x-4)\le0$ on $[1,4]$. The level term gains $2m\Delta$.

(c) $A_\rho$ decreases in $\rho$. (d) The lattice frame uses only $|\lambda|$.
\end{proof}

By Lemma~\ref{lem:U}(b), lowering the level by $\Delta$ gains two units of mass, and the saturated lattice loses at most
$\Delta\int_0^12(1-y)\,dy=\Delta$. This is the source of the slope $1$ in $t$.

\subsection{The table}
A \emph{node} is a frame together with a rational number $\lambda_k$ with $0<|\lambda_k|\le\frac12$. Its value
$t_k=\log(1/|\lambda_k|)$ is the parameter of its entries. An \emph{entry} of a node is a pair of rationals
$(\rho_k,D_k)$ for which a dual datum admissible at $t_k$ with $D^F_{\rho_k}\ge D_k$ is certified as in
Section~\ref{ssec:cert}. Our table has $24$ lattice nodes and $13$ bent nodes, with $151$ and $268$ entries. Lattice
nodes serve both signs, and bent nodes serve $s=-1$. Appendix~\ref{app:table} lists them.

\begin{definition}\label{def:Dlow}
For a sign $s$, $t>0$ and $\rho>0$, a number $D$ is a \emph{candidate} at $(s,t,\rho)$ if it arises in one of two ways
from entries of nodes serving the sign $s$.
\begin{enumerate}[label=(\Roman*)]
\item (interpolation) Two entries $(\rho_i,D_i)$ and $(\rho_j,D_j)$ of nodes on the same frame with $t_i<t_j$,
 $t_j-t_i\le\frac45$, $t=\theta t_i+(1-\theta)t_j$ with $\theta\in[0,1]$, and $\theta\rho_i+(1-\theta)\rho_j\le\rho$. Then
 $D=\theta D_i+(1-\theta)D_j$.
\item (transport) One entry $(\rho_k,D_k)$ with $t_k\le t$ and a slope $m\in\{0,\frac14,\frac12,\frac34,1\}$ if the node
 is a lattice node, or $m=0$, with $\rho_k+(4+m)(t-t_k)\le\rho$. Then $D=D_k+(2m-m^2)(t-t_k)$.
\end{enumerate}
Let $\Dlow_s(t,\rho)$ be the largest candidate, or $-\infty$ if there is none.
\end{definition}

\begin{theorem}[uniform decay]\label{thm:U}
Let $\lambda$ be rational with $0<|\lambda|<1$, $s=\operatorname{sign}\lambda$ and $t=\log(1/|\lambda|)$. If $D$ is a
candidate at $(s,t,\rho)$ with $\rho>0$, then for every $\varepsilon>0$ and all large $n$,
$|\tilde Q_n(\xi+u)|\le e^{-(D-\varepsilon)n^2}$ whenever $|u|\le e^{-(\rho+\varepsilon)n}$.
\end{theorem}

\begin{proof}
For an interpolation candidate, the mixture of the two certified data with weights $\theta$ and $1-\theta$ is
admissible at $t$ and has dual value at least $D$ at $\theta\rho_i+(1-\theta)\rho_j$, by Lemma~\ref{lem:U}(a). For a
transport candidate the transported datum of Lemma~\ref{lem:U}(b) does the same. Lemma~\ref{lem:U}(c) passes to $\rho$,
and Lemma~\ref{lem:U}(d) allows lattice nodes for $s=-1$. Theorem~\ref{thm:LD} with $\rho+\varepsilon$ in place of $\rho$,
and the monotonicity in $\rho$, give the claim.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\lambda=a/b$ and $P_n=\tilde d_n\tilde Q_n\in\Z[X]$, of degree at most $2n$. Since $0<|\lambda|\le\frac12$, Theorem~\ref{thm:types}
shows that all type constants are nonzero at $\lambda$, and Corollary~\ref{cor:band} gives a band nonvanishing datum on
$(\frac1{13},\frac43)$ for $(P_n)$. So $M=2(\frac43-\frac1{13})=\frac{98}{39}$.

Let $D=\Dlow_s(t,\rho)$, attained by a candidate. By Theorem~\ref{thm:U}, $|\tilde Q_n(\xi+u)|\le e^{-(D-\varepsilon)n^2}$
for $|u|\le e^{-(\rho+\varepsilon)n}$ and $n$ large. By Theorem~\ref{thm:content}, $\tilde d_n\le e^{-(c(a,b)-\varepsilon)n^2}$
whenever $\tilde Q_n\ne0$. When $\tilde Q_n=0$, $P_n=0$. Hence
\[
 |P_n(\xi+u)|\le e^{-(\eta-2\varepsilon)n^2}\qquad(|u|\le e^{-(\rho+\varepsilon)n}),
\]
with $\eta=D+c(a,b)>0$. Theorem~\ref{thm:criterion} with $\kappa=2$ and $(\alpha,\beta)=(\frac1{13},\frac43)$ gives the
measure.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:table}]
Each entry is Theorem~\ref{thm:main} at one candidate. For example, at $\lambda=\frac13$ the lattice node $\frac13$ has
the entry $\rho=\frac{35}2$, $D=-2.624336\ldots$, and $c(1,3)=4.251084\ldots$. So $\eta=1.626747\ldots$ and
$\rho\max(2/\eta,39/98)=21.5153\ldots$. At $\lambda=-\frac13$ the bent node $-\frac13$ on $\Gamma_3$ has the entry
$\rho=18$, $D=0.336425\ldots$, and $c(-1,3)=2.691502\ldots$, which gives $11.8893\ldots$. At $\lambda=\frac12$ the entry
$\rho=\frac{31}2$, $D=-4.593612\ldots$ and $c(1,2)=4.729424\ldots$ give $\eta=0.135812\ldots$ and $228.2564\ldots$.
The other entries of Table~\ref{tab:values} are computed in the same way.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:two}]
\emph{The ranges.} For $\lambda=2/b$ with odd $b\ge13$ take the transport with slope $m=1$ of entry $31$, which lies at
the lattice node $\frac2{13}$. Its margin is $\eta(b)=D_{31}+\log(b/13)+c(2,b)$. At $b=13$ it is $0.0191\ldots>0$, and
\[
 \frac{d\eta}{db}=\frac1b+\frac8{3b}-\frac9{4(b-2)}=\frac{17b-88}{12b(b-2)}>0\qquad(b\ge13).
\]
For $\lambda=-2/b$ with odd $b\ge11$ take the transport with slope $m=0$ of entry $308$, at the bent node
$-\frac2{11}$. Its margin is $\eta(b)=D_{308}+c(-2,b)$. At $b=11$ it is $0.4125\ldots>0$, and
\[
 \frac{d\eta}{db}=\frac8{3b}-\frac9{4(b+2)}=\frac{5b+64}{12b(b+2)}>0\qquad(b\ge11).
\]
So the margin stays positive on both ranges, and Theorem~\ref{thm:main} gives a finite measure.

\emph{The tables.} Each value is Theorem~\ref{thm:main} at the indicated candidate. For example entry $308$ has
$\rho=\frac{91}4$ and $D=5335835236283847/5000000000000000$, and at $\lambda=-\frac2{11}$ it gives
$\eta=0.412567\ldots$ and $110.2849\ldots$. At $-\frac3{50}$, $\frac4{167}$ and $-\frac4{177}$ the margins are
$0.004394\ldots$, $0.004562\ldots$ and $0.008292\ldots$. A finite measure implies irrationality.
\end{proof}

\begin{remark}[ranges without a measure]
The margin $\eta$ is at most $0$ for every $\rho$ when $|a|\ge2$ and $b$ is small, for instance for $\Li_2(2/11)$ and
$\Li_2(-2/9)$. Near the first denominators with $\eta>0$ the margin is small and the measure is large. This remark is
not part of the formal proof.
\end{remark}

\section{Proofs of Tang's estimates}\label{sec:tangproofs}

Tang's bounds for the denominators exist only as Lean code \cite{TangLi2}. In this section we give paper proofs of all
of them that Section~\ref{sec:content} uses. For the medium primes we also evaluate Tang's profile integral in closed
form, which gives the constant $c_{\rm med}$ of Proposition~\ref{prop:tang}(b). These are the bound at a prime that divides none of $a$, $b$ and $b-a$,
the bound at a prime that divides $b$, the bounds at the medium, outer and large primes, and the sums over primes in
Proposition~\ref{prop:tang}. We also prove Lemma~\ref{lem:V}, which is Tang's lemma with one added parameter. The
proofs follow the Lean statements and constants. At two places, the medium primes and the primes dividing $b$, our
argument is shorter than the formal one. The statements are the same, and Remarks~\ref{tp:rem:medium}
and~\ref{tp:rem:b} describe the differences.

Throughout, $p$ is a prime and $v=v_p$, with $v(0)=+\infty$. For $P=A_0+A_1X\in\Q[X]$ we write
$\vG(P)=\min(v(A_0),v(A_1))$. The Gauss valuation satisfies $\vG(P+P')\ge\min(\vG P,\vG P')$ and
$\vG(PP')\ge\vG P+\vG P'$. The rational $\lambda=a/b$ is as in Section~\ref{sec:content}, so $0<|\lambda|<1$. We put
$r=\lambda/(1-\lambda)$, $L=L_p(n)=\lfloor\log_p(7n-2)\rfloor$ and $q_k=\lfloor kn/p\rfloor$ for $k=1,2,3,4$.

\subsection{The functional}\label{tp:ssec:functional}
For a polynomial $Q$ put
\[
 \mathcal G(Q)=\sum_{x\ge1}\lambda^xQ(x).
\]
The series converges absolutely since $|\lambda|<1$, and $\mathcal G(x^k)=\Li_{-k}(\lambda)$. In this notation the
functional \eqref{eq:functional} is
\begin{equation}\label{tp:eq:Lambda}
 \Lambda_X(R)=\mathcal G\bigl((xq)'\bigr)+\sum_{l=1}^{K}R_l\,l\lambda^{-l}(X-\tau_l)
\end{equation}
for a rational function $R=F/D_K$ with $F$ a polynomial. Here $q$ is the polynomial part of $R$ and $R_l$ is its residue
at $x=-l$. Indeed $\Lambda_X(x^k)=(k+1)\Li_{-k}(\lambda)=\mathcal G((x\cdot x^k)')$. The \emph{binomial moments} are
\[
 G(k)=\mathcal G\Bigl(\binom xk\Bigr)=\sum_{x\ge1}\lambda^x\binom xk .
\]
So $G(0)=r$ and $G(k)=\lambda^k/(1-\lambda)^{k+1}=r^k/(1-\lambda)$ for $k\ge1$.

\begin{lemma}\label{tp:lem:shift}
For every polynomial $Q$ and every integer $M\ge0$,
\[
 \mathcal G(Q)=-\sum_{m=0}^{M-1}\lambda^{-m}Q(-m)+\lambda^{-M}\mathcal G\bigl(Q(x-M)\bigr),
\]
and $G(k+1)=r\bigl(G(k)+\binom1{k+1}\bigr)$ for $k\ge0$.
\end{lemma}

\begin{proof}
Shifting the summation variable gives
\[
 \mathcal G(Q(x-1))=\lambda\sum_{y\ge0}\lambda^yQ(y)=\lambda(Q(0)+\mathcal G(Q)).
\]
So $\mathcal G(Q)=\lambda^{-1}\mathcal G(Q(x-1))-Q(0)$, and induction on $M$ gives the first identity. With
$Q=\binom x{k+1}$ the same shift reads $\mathcal G(\binom{x+1}{k+1})=\lambda^{-1}(G(k+1)-\lambda\binom1{k+1})$.
Since
$\binom{x+1}{k+1}=\binom x{k+1}+\binom xk$, this gives
\[
 G(k+1)(\lambda^{-1}-1)=G(k)+\binom1{k+1},
\]
and $(\lambda^{-1}-1)^{-1}=r$.
\end{proof}

\subsection{Integer-valued polynomials}
The next lemma collects three classical facts. We use the convention $\lfloor\log_pd\rfloor=0$ for $d\le1$.

\begin{lemma}\label{tp:lem:intval}
Let $Q\in\Q[x]$ have degree at most $d$, and let $v(Q(i))\ge\gamma$ for $0\le i\le d$.
\begin{enumerate}[label=(\alph*)]
\item $v(Q(m))\ge\gamma$ and $v(\Delta^kQ(m))\ge\gamma$ for every integer $m$ and every $k\ge0$, where $\Delta$ is the
 forward difference.
\item For every integer $m$ and every $s\ge0$, the coefficient of $y^s$ in $Q(m+y)$ has valuation at least
 $\gamma-s\lfloor\log_pd\rfloor$. In particular $v(Q'(m))\ge\gamma-\lfloor\log_pd\rfloor$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Newton's formula gives $Q(x)=\sum_{k\le d}\Delta^kQ(0)\binom xk$ with
$\Delta^kQ(0)=\sum_{i\le k}(-1)^{k-i}\binom kiQ(i)$. The binomial coefficients $\binom mk$ are integers for every integer
$m$, and differences of values at integers are integral combinations of such values.

(b) By (a), $Q(m+y)=\sum_{k\le d}\Delta^kQ(m)\binom yk$, so it suffices to show that the coefficient $\beta_{k,s}$ of
$y^s$ in $\binom yk$ satisfies $v(\beta_{k,s})\ge-s\lfloor\log_pk\rfloor$ for $1\le k\le d$. For $s=0$ this holds since
$\beta_{k,0}=0$. From $\binom yk=\frac yk\binom{y-1}{k-1}$ and $\binom{y-1}{k-1}=\sum_{i<k}(-1)^{k-1-i}\binom yi$ we get
$\beta_{k,s}=\frac1k\sum_{i<k}(-1)^{k-1-i}\beta_{i,s-1}$ for $s\ge1$. Here $\beta_{0,s-1}=[s=1]$. Since
$v(k)\le\lfloor\log_pk\rfloor$, induction on $s$ gives the claim.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:V}}\label{tp:ssec:V}
We prove the three parts of Lemma~\ref{lem:V}, with $f\ge0$ and $v(r)\ge-f$. For $f=0$ these are Tang's lemmas.

(a) We have $G(0)=r$. By Lemma~\ref{tp:lem:shift}, $G(k+1)=r(G(k)+\binom1{k+1})$, and $\binom1{k+1}\in\{0,1\}$. If
$v(G(k))\ge-(k+1)f$, then $v(G(k+1))\ge-f+\min(-(k+1)f,0)=-(k+2)f$.

(b) Let $g$ have degree at most $d$ with $v(g(i))\ge\gamma$ for $0\le i\le d$. The value of $\Lambda$ on $g$ is
$\mathcal G(h)$ with $h=(xg)'=g+xg'$, a polynomial of degree at most $d$. By Lemma~\ref{tp:lem:intval},
$v(h(m))\ge\gamma-\lfloor\log_pd\rfloor$ for every integer $m$. Newton's formula and linearity give
$\mathcal G(h)=\sum_{k\le d}\Delta^kh(0)\,G(k)$, and (a) gives $v(G(k))\ge-(d+1)f$ for $k\le d$. The same argument
shows, for every polynomial $h$ of degree at most $d$,
\begin{equation}\label{tp:eq:Gbound}
 v(\mathcal G(h))\ge\min_{0\le i\le d}v(h(i))-(d+1)f .
\end{equation}

(c) Let $q$ be the polynomial part of $S_nD_n^3\binom xi\binom xj/D_{4n}$. Lemma~\ref{tp:lem:gram}(b) below shows
that $q=0$ if $i+j<n$, and otherwise $\deg q\le d=i+j-n$ and $v(q(m))\ge-\lfloor\log_p(3n+i+j)\rfloor\ge-L$ for every
integer $m$, since $3n+i+j\le7n-2$. Then (b) gives $v(U_{ij})\ge-L-\lfloor\log_pd\rfloor-(d+1)f\ge-2L-f(i+j-n+1)$.
\qed

\subsection{The entries of the binomial Gram matrix}
Put $F_{ij}=S_nD_n^3\binom xi\binom xj$ for $0\le i,j<2n$, so that the entries \eqref{eq:entry} are
$E_{ij}=\Lambda_X(F_{ij}/D_{4n})$.

\begin{lemma}\label{tp:lem:gram}
Let $0\le i,j<2n$ and $1\le l\le4n$.
\begin{enumerate}[label=(\alph*)]
\item The residue of $F_{ij}/D_{4n}$ at $-l$ is an integer. It is $0$ for $l\le n$.
\item The polynomial part $q_{ij}$ of $F_{ij}/D_{4n}$ is $0$ if $i+j<n$. Otherwise it has degree at most $i+j-n$, and
 $v(q_{ij}(m))\ge-\lfloor\log_p(3n+i+j)\rfloor$ for every prime $p$ and every integer $m$.
\item $\tilde Q_n=\det[E_{ij}]_{i,j<2n}$. If $T$ is the coefficient matrix of polynomials $e_0,\dots,e_{2n-1}$ of degree
 below $2n$, then $\det[\Lambda_X(W_ne_ie_j)]=(\det T)^2Q_n$.
\item If $4n<p^2$, then $v(S_n^{2n}/F_n)=N_p(n)$ with
 $N_p(n)=2n(q_4-3q_1)-2\sum_{i<2n}\lfloor i/p\rfloor$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\binom{x+n}n=D_n(x)/n!$. Then $F_{ij}=(4n)!\,P_{ij}$ with $P_{ij}=\binom{x+n}n^3\binom xi\binom xj$, a polynomial
of degree $3n+i+j$ with integer values at the integers.

(a) The residue is $(4n)!P_{ij}(-l)/\prod_{l'\ne l}(l'-l)$, the product over $1\le l'\le4n$. The product equals
$(-1)^{l-1}(l-1)!(4n-l)!$, so the residue is $\pm4n\binom{4n-1}{l-1}P_{ij}(-l)$, an integer. For $l\le n$ the factor
$D_n(-l)$ vanishes.

(b) Expand $P_{ij}=\sum_{k\le3n+i+j}\pi_k\binom{x+4n}k$ with $\pi_k\in\Z$. For $k\ge4n$,
\[
 (4n)!\binom{x+4n}k=D_{4n}(x)\binom x{k-4n}\Big/\binom k{4n},
\]
and for $k<4n$ the term has degree below $4n$. So
\[
 q_{ij}=\sum_{4n\le k\le3n+i+j}\pi_k\binom x{k-4n}\Big/\binom k{4n}.
\]
By Kummer's theorem $v(\binom k{4n})\le\lfloor\log_pk\rfloor$, which gives both claims.

(c) The polynomials $\binom xi$ have leading coefficients $1/i!$. So the coefficient matrix of $(\binom xi)_{i<2n}$ is
triangular with determinant $\prod_{i<2n}1/i!$. The Gram matrix is bilinear in the basis. Hence
$\det[E_{ij}]=S_n^{2n}\prod_{i<2n}(i!)^{-2}Q_n=\tilde Q_n$, and the second statement holds for the same reason.

(d) For $m<p^2$ we have $v(m!)=\lfloor m/p\rfloor$. Apply this to $(4n)!$, $n!$ and $i!$ with $i<2n$.
\end{proof}

\subsection{Three determinant lemmas}
The following lemma is used at every prime.

\begin{lemma}\label{tp:lem:det}
Let $M$ be an $h\times h$ matrix over $\Q[X]$.
\begin{enumerate}[label=(\alph*)]
\item If $\vG(M_{ij})\ge u_i+u'_j$ for all $i,j$, then $\vG(\det M)\ge\sum_iu_i+\sum_ju'_j$.
\item Let $M=WC$ with $W$ of size $h\times I$ and $C$ of size $I\times h$ for a finite index set $I$. Suppose
 $\vG(W_{is})\ge\omega_s$ and $\vG(C_{sj})\ge\kappa_s$ for all $i,j$ and $s\in I$. Let $\mathrm{rk}:I\to\Z_{\ge0}$ be
 injective and $\theta$ a nondecreasing function with $\theta(\mathrm{rk}(s))\le\omega_s+\kappa_s$ for all $s$. Then
 $\vG(\det M)\ge\sum_{t<h}\theta(t)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each term of the Leibniz expansion is a product of entries $M_{i\pi(i)}$, with Gauss valuation at least
$\sum_iu_i+\sum_iu'_{\pi(i)}$.

(b) By the Cauchy--Binet formula $\det M=\sum_S\det W_{\cdot,S}\det C_{S,\cdot}$ over the subsets $S\subset I$ of size
$h$. By (a) with constant row weights, $\vG(\det W_{\cdot,S})\ge\sum_{s\in S}\omega_s$, and similarly for $C$. So each term
has Gauss valuation at least $\sum_{s\in S}\theta(\mathrm{rk}(s))$. The ranks of $S$ are $h$ distinct nonnegative
integers. Since $\theta$ is nondecreasing, their sum is at least $\sum_{t<h}\theta(t)$.
\end{proof}

The third lemma treats a Hankel matrix plus point masses at nodes that are congruent modulo $p$.

\begin{lemma}\label{tp:lem:rankone}
Let $H_{ij}=V_{ij}+\sum_{\sigma}\sum_{t<C_\sigma}\gamma_{\sigma,t}\,x_{\sigma,t}^{\,i+j}$ for $0\le i,j<h$, where
$\sigma$ runs over a finite set. Suppose that $\vG(V_{ij})\ge0$, that the $x_{\sigma,t}$ are distinct integers with
$x_{\sigma,t}\equiv x_{\sigma,0}\pmod p$, and that $\vG(\gamma_{\sigma,t})\ge w_{\sigma,t}$ with $w_{\sigma,t}$
nondecreasing in $t$. Then
\[
 \vG(\det H)\ge\sum_\sigma\sum_{k<C_\sigma}\min(w_{\sigma,k}+2k,0).
\]
\end{lemma}

\begin{proof}
Fix $\sigma$ and write $x_t=x_{\sigma,t}$. Newton interpolation on the nodes $x_0,x_1,\dots$ gives
$y^i=\sum_{k\le i}h_{i-k}(x_0,\dots,x_k)\prod_{s<k}(y-x_s)$, where $h_m$ is the complete homogeneous symmetric
polynomial. At $y=x_t$ the terms with $k>t$ vanish. Put $A_{i,(\sigma,k)}=p^kh_{i-k}(x_0,\dots,x_k)$ and
$T_{k,t}=p^{-k}\prod_{s<k}(x_t-x_s)$. Then $v(A_{i,(\sigma,k)})\ge k$, the $T_{k,t}$ are $p$-integral, and
$x_t^i=\sum_{k\le t}A_{i,(\sigma,k)}T_{k,t}$. Hence
\[
 \sum_t\gamma_{\sigma,t}x_t^{i+j}=\sum_{k,k'}A_{i,(\sigma,k)}M^\sigma_{kk'}A_{j,(\sigma,k')},\qquad
 M^\sigma_{kk'}=\sum_{t\ge\max(k,k')}T_{k,t}T_{k',t}\gamma_{\sigma,t}.
\]
Since $w$ is nondecreasing, $\vG(M^\sigma_{kk'})\ge w_{\sigma,\max(k,k')}\ge\frac12(w_{\sigma,k}+w_{\sigma,k'})$.

Let $I$ consist of $h$ slots $s$ with $\rho_s=w_s=0$ and the slots $(\sigma,k)$ with $\rho=k$ and $w=w_{\sigma,k}$. Then
$H=\tilde A\,\mathrm{diag}(V,M)\,\tilde A^{T}$ with $\tilde A=[\,\mathrm{Id}\mid A\,]$, where $M$ is block diagonal with
blocks $M^\sigma$. The column $s$ of $\tilde A$ has valuation at least $\rho_s$, and the entry $(s,s')$ of the middle
matrix has Gauss valuation at least $\frac12(w_s+w_{s'})$. By the Cauchy--Binet formula and
Lemma~\ref{tp:lem:det}(a), every term of $\det H$ has Gauss valuation at least
$\sum_{s\in S}(\rho_s+\frac12w_s)+\sum_{s\in S'}(\rho_s+\frac12w_s)$ for two sets $S,S'\subset I$. This is at least
$2\sum_{s\in I}\min(\rho_s+\frac12w_s,0)=\sum_{\sigma,k}\min(w_{\sigma,k}+2k,0)$.
\end{proof}

\subsection{Primes not dividing $ab(b-a)$, and large primes}

\begin{lemma}\label{tp:lem:units}
If $p\nmid ab(b-a)$, then $\lambda$, $\lambda^{-1}$, $1-\lambda$ and $r$ are $p$-adic units.
\end{lemma}

\begin{proof}
We have $\lambda=a/b$, $1-\lambda=(b-a)/b$ and $r=a/(b-a)$.
\end{proof}

\begin{proposition}\label{tp:prop:fallback}
Let $p\nmid ab(b-a)$ and $n\ge1$.
\begin{enumerate}[label=(\alph*)]
\item $\vG(E_{ij})\ge-2L$ for all $i,j<2n$, and $\vG(\tilde Q_n)\ge-4nL$.
\item If $p>4n$, then $\vG(E_{ij})\ge0$ and $\vG(\tilde Q_n)\ge0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \eqref{tp:eq:Lambda}, $E_{ij}=U_{ij}+\sum_lc_l\,l\lambda^{-l}(X-\tau_l)$ with $c_l$ the residues of
Lemma~\ref{tp:lem:gram}(a). Lemma~\ref{lem:V}(c) with $f=0$ gives $v(U_{ij})\ge-2L$. The $c_l$ are integers and
$\lambda^{-1}$ is a unit. Since $\lambda$ is a unit and $c\le4n\le7n-2$, each term $\lambda^c/c^2$ of $\tau_l$ has
valuation at least $-2L$, so $\vG(X-\tau_l)\ge-2L$. Lemma~\ref{tp:lem:det}(a) with $u_i=u'_j=-L$ and
Lemma~\ref{tp:lem:gram}(c) give the bound for $\tilde Q_n$.

(b) Now $(4n)!$, $n!$ and $i!$ for $i<2n$ are units, and so is every integer in $[1,4n]$. So $\binom xi\in\Z_{(p)}[x]$,
and division by the monic $D_{4n}$ keeps the polynomial part $q_{ij}$ in $\Z_{(p)}[x]$. Then $(xq_{ij})'$ has
$p$-integral coefficients, so its values at integers are $p$-integral, and $\mathcal G((xq_{ij})')$ is $p$-integral by
\eqref{tp:eq:Gbound} with $f=0$. The residues are integers and $\tau_l$ is $p$-integral since $l<p$.
\end{proof}

At a prime $p\nmid ab(b-a)$ with $p>4n$ we therefore have $v_p(\cont\tilde Q_n)\ge0$. This is
Proposition~\ref{prop:tang}(d).

\subsection{Primes dividing $b$}\label{tp:ssec:b}
Let $e=v_p(b)\ge1$. Then $v(\lambda^{-1})=e$, $r=a/(b-a)$ is a unit and $v(1/(1-\lambda))=e$. Put
\[
 A_2(n)=\sum_{k<2n-1}\Bigl(n+1+\Bigl\lfloor\frac k3\Bigr\rfloor\Bigr).
\]

\begin{proposition}\label{tp:prop:b}
If $p\mid b$ and $e=v_p(b)$, then $\vG(\tilde Q_n)\ge e\,A_2(n)-4nL$ for every $n\ge1$.
\end{proposition}

The proof writes the Gram matrix as a product $WC$ through slots attached to the poles, as Tang does for $p=2$ at
$\lambda=\frac12$. The weight of a pole slot comes from the factor $\lambda^{-m}$, which is $p$-adically small. The
factorization rests on a reflection formula for $\Lambda_X$.

\begin{lemma}\label{tp:lem:reflect}
Let $K\ge1$, $R=F/D_K$ with $F$ a polynomial, $q$ the polynomial part of $R$ and $c_m$ the residue of $R$ at $-m$. For
$1\le m\le K$ write $R=c_m/y+r_0^{(m)}+r_1^{(m)}y+O(y^2)$ with $y=x+m$. Put $\mathrm{C}_K=\sum_{k=1}^K\lambda^{-k}/k^2$.
Then
\[
 \Lambda_X(R)=-R(0)+\sum_{m=1}^K\lambda^{-m}\bigl(mc_m(X+\mathrm{C}_K)-r_0^{(m)}+mr_1^{(m)}\bigr)+\mathcal T(R),
\]
\[
 \mathcal T(R)=\lambda^{-K-1}\mathcal G\bigl(h(x-K-1)\bigr)-\sum_{l=1}^Kc_l\,l\sum_{k=K-l+1}^{K}\frac{\lambda^{-l-k}}{k^2},
 \qquad h=(xq)'.
\]
\end{lemma}

\begin{proof}
Lemma~\ref{tp:lem:shift} with $M=K+1$ gives
$\mathcal G(h)=-\sum_{m=0}^K\lambda^{-m}h(-m)+\lambda^{-K-1}\mathcal G(h(x-K-1))$. Since
$xq=xR-\sum_lc_l+\sum_l lc_l/(x+l)$, we have $h=(xR)'-\sum_llc_l/(x+l)^2$. Near $x=-m$,
$xR=(y-m)R=-mc_m/y+\text{const}+(r_0^{(m)}-mr_1^{(m)})y+O(y^2)$, so the double pole of $(xR)'$ at $-m$ is
$mc_m/y^2$ and its regular value is $r_0^{(m)}-mr_1^{(m)}$. Hence, with $c_0=0$ and
$r_0^{(0)}=R(0)$, $r_1^{(0)}=0$,
\[
 h(-m)=r_0^{(m)}-mr_1^{(m)}-\sum_{l\ne m}\frac{lc_l}{(l-m)^2}\qquad(0\le m\le K).
\]
On the other side, $l\lambda^{-l}\tau_l=\sum_{m=0}^{l-1}l\lambda^{-m}/(l-m)^2$. Inserting both into
\eqref{tp:eq:Lambda}, the double sums combine to
\[
 \sum_lc_l\,l\Bigl(\sum_{\substack{0\le m\le K\\ m\ne l}}\frac{\lambda^{-m}}{(l-m)^2}-\sum_{m<l}\frac{\lambda^{-m}}{(l-m)^2}\Bigr)
 =\sum_lc_l\,l\lambda^{-l}\sum_{k=1}^{K-l}\frac{\lambda^{-k}}{k^2}.
\]
Write the inner sum as $\mathrm C_K-\sum_{k=K-l+1}^K\lambda^{-k}/k^2$. Collecting terms gives the formula.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{tp:prop:b}]
Apply Lemma~\ref{tp:lem:reflect} with $K=4n$ to $R=F_{ij}/D_{4n}$. We have $R(0)=[i=j=0]$, since
$S_nD_n(0)^3/D_{4n}(0)=1$ and $\binom0i=[i=0]$. For $1\le m\le n$ the function $R$ has a zero of order at least two at
$-m$, so $c_m=r_0^{(m)}=r_1^{(m)}=0$.

\emph{The node terms.} Let $n<m\le4n$ and $y=x+m$. Put
$\chi(y)=S_nD_n(x)^3/\prod_{l\ne m}(x+l)=\sum_t\chi_ty^t$, $f_s=[y^s]\binom xi$ and $g_s=[y^s]\binom xj$. Then
$R=\chi\binom xi\binom xj/y$, so $c_m$, $r_0^{(m)}$ and $r_1^{(m)}$ are the coefficients of $y^0$, $y^1$, $y^2$ in
$\chi\binom xi\binom xj$. Hence the node term equals $\lambda^{-m}\sum_{s,s'\le2}f_s\mathcal K^{(m)}_{ss'}g_{s'}$ with
\[
 \mathcal K^{(m)}_{ss'}=\sum_{t=0}^{2-s-s'}\chi_t\beta_{t+s+s'},\qquad
 \beta_0=m(X+\mathrm C_{4n}),\ \beta_1=-1,\ \beta_2=m,
\]
and $\mathcal K^{(m)}_{ss'}=0$ for $s+s'>2$. We bound the factors.
\begin{itemize}[leftmargin=*]
\item $v(f_s)\ge-sL$ and $v(g_s)\ge-sL$, by Lemma~\ref{tp:lem:intval}(b) with $\gamma=0$ and $d<2n$.
\item $\chi_0$ is the residue of $S_nW_n$ at $-m$, an integer by Lemma~\ref{tp:lem:gram}(a). The quotient
 $\chi(y)/\chi_0=\prod_{i\le n}(1+\frac y{i-m})^3\prod_{l\ne m}(1+\frac y{l-m})^{-1}$ has as coefficient of $y^t$
 a polynomial with integer coefficients, homogeneous of degree $t$, in numbers $1/(i-m)$, $1/(l-m)$ of valuation at
 least $-\lfloor\log_p4n\rfloor\ge-L$. So $v(\chi_t)\ge-tL$.
\item $v(\lambda^{-k}/k^2)=ek-2v_p(k)\ge k-2v_p(k)\ge0$, since $k\ge p^{v_p(k)}\ge2^{v_p(k)}\ge2v_p(k)$. So
 $v(\mathrm C_{4n})\ge0$ and $\vG(\beta_t)\ge0$.
\end{itemize}
Hence $\vG(\mathcal K^{(m)}_{ss'})\ge-(2-s-s')L$, and
$\vG\bigl(\lambda^{-m}\sum_{s'}\mathcal K^{(m)}_{ss'}g_{s'}\bigr)\ge em+(s-2)L$.

\emph{The tail.} Let $h=(xq_{ij})'$. By Lemma~\ref{tp:lem:gram}(b) and Lemma~\ref{tp:lem:intval}(b),
$v(h(m))\ge-2L$ for every integer $m$. Since $r$ is a unit, \eqref{tp:eq:Gbound} with $f=0$ shows that
$v(\mathcal G(h(x-4n-1)))\ge-2L$. In the second part of $\mathcal T$, $c_l$ is an integer, $l+k\ge4n+1$ and
$v(k^2)\le2L$. So $v(\mathcal T(R))\ge(4n+1)e-2L$.

\emph{The factorization.} Let $I$ consist of a constant slot $0$, the node slots $(m,s)$ with $n<m\le4n$ and
$0\le s\le2$, and $2n$ tail slots $j'$. Put
\begin{gather*}
 W_{i,0}=[i=0],\qquad C_{0,j}=-[j=0],\\
 W_{i,(m,s)}=f_s,\qquad C_{(m,s),j}=\lambda^{-m}\sum_{s'}\mathcal K^{(m)}_{ss'}g_{s'},\\
 W_{i,j'}=\mathcal T(F_{ij'}/D_{4n}),\qquad C_{j',j}=[j'=j].
\end{gather*}
Then $[E_{ij}]=WC$ by Lemma~\ref{tp:lem:reflect}. The weights are $\omega_0=\kappa_0=0$,
$\omega_{(m,s)}=-sL$, $\kappa_{(m,s)}=em+(s-2)L$, $\omega_{j'}=(4n+1)e-2L$ and $\kappa_{j'}=0$. Rank the slots by
$\mathrm{rk}(0)=0$, $\mathrm{rk}(m,s)=3(m-n-1)+s+1$ and $\mathrm{rk}(j')=9n+1+j'$, and put $\theta(0)=-2L$ and
$\theta(t)=e\min(n+1+\lfloor(t-1)/3\rfloor,4n+1)-2L$ for $t\ge1$. Then $\theta$ is nondecreasing, and
$\theta(\mathrm{rk}(s))=\omega_s+\kappa_s$ for every slot except the constant one, where $\theta(0)\le0$. By
Lemma~\ref{tp:lem:det}(b) and Lemma~\ref{tp:lem:gram}(c),
\[
 \vG(\tilde Q_n)\ge\sum_{t<2n}\theta(t)=-4nL+e\sum_{k=0}^{2n-2}\Bigl(n+1+\Bigl\lfloor\frac k3\Bigr\rfloor\Bigr)=eA_2(n)-4nL,
\]
since $n+1+\lfloor(2n-2)/3\rfloor\le4n+1$.
\end{proof}

\begin{remark}\label{tp:rem:b}
The formal proof uses the finite identity of Lemma~\ref{tp:lem:shift} and the same slots. It writes the node terms
through the derivatives of $1/\prod_{l\ne m}(x+l)$ and keeps the part of $\mathrm C_K$ beyond $K$ in the tail. The
Laurent coefficients used here give the same matrices $W$ and $C$ up to the bookkeeping of these terms. The weights and
the bound are Tang's, with $e$ in place of $1$.
\end{remark}

\subsection{Medium primes}\label{tp:ssec:medium}
In this subsection $p\ge5$ is a prime with $p\nmid ab(b-a)$, $p\le n$ and $4n<p^2$. We prove Tang's bound at such
primes.

\begin{proposition}\label{tp:prop:medium}
Under these assumptions $\vG(\tilde Q_n)\ge M_p(n)$, where
\begin{multline*}
 M_p(n)=n(3q_4-6q_1-4q_2-6)+p\bigl(q_1(2q_1-q_4+2)+q_2(q_2+1)\bigr)\\
 +\min(n-q_1p,\,4n-q_4p)+q_4-2q_1 .
\end{multline*}
\end{proposition}

We use the residue classes of Section~\ref{sec:nv}, now for the prime $p$. For $0\le\sigma<p$ let $a_\sigma$ be the
number of $i\in[1,n]$ and $c_\sigma$ the number of $l\in[1,4n]$ with $i\equiv\sigma$, $l\equiv\sigma\pmod p$, and put
$\nu_\sigma=3a_\sigma-c_\sigma-1+[\sigma=0]$. For a polynomial $E\in\Z[x]$ and a class $\sigma$, the \emph{local order}
$o_\sigma(E)$ is the largest $o\ge0$ with $E(-\sigma+pu)\in p^ou^o\Z_{(p)}[u]$.

\begin{proposition}[local bound for the entries]\label{tp:prop:entry}
For all $E,E'\in\Z[x]$,
\[
 \vG\bigl(\Lambda_X(W_nEE')\bigr)\ge\min_{0\le\sigma<p}\bigl(\nu_\sigma+o_\sigma(E)+o_\sigma(E')\bigr).
\]
\end{proposition}

The proof uses the ring $\mathcal O$ of rational functions $g/h$ with $g,h\in\Z_{(p)}[u]$, $h(0)$ a unit and all other
coefficients of $h$ divisible by $p$. This ring is closed under sums, products and $d/du$. Its elements take
$p$-integral values at every integer $u$, since $h(u)\equiv h(0)\pmod p$. If $g\in\mathcal O$ and $k\in\Z$, then
$(g(u)-g(-k))/(u+k)\in\mathcal O$. Indeed, the numerator of $g(u)-g(-k)$ over the denominator $h(u)h(-k)$ lies in
$\Z_{(p)}[u]$ and vanishes at $-k$, and $h(-k)$ is a unit.

\begin{proof}[Proof of Proposition~\ref{tp:prop:entry}]
Let $R=W_nEE'$, let $R_l$ be its residue at $-l$, and let $\mu=\min_\sigma(\nu_\sigma+o_\sigma(E)+o_\sigma(E'))$. By
\eqref{tp:eq:Lambda}, $\Lambda_X(R)=\mathcal G(\Phi')+\sum_lR_l\,l\lambda^{-l}(X-\tau_l)$ with $\Phi=xq$ and $q$ the
polynomial part of $R$.

\emph{The pole terms.} Let $l$ be in the class $\sigma$. Every factor $i-l$ of $D_n(-l)$ with $i\equiv\sigma$ is
divisible by $p$, and $v(\prod_{l'\ne l}(l'-l))=c_\sigma-1$ since $0<|l'-l|<p^2$. Writing $-l=-\sigma+pu$ with
$u\in\Z$ gives $v(E(-l))\ge o_\sigma(E)$. Hence
\begin{equation}\label{tp:eq:resval}
 v(R_l)\ge3a_\sigma-c_\sigma+1+o_\sigma(E)+o_\sigma(E').
\end{equation}
Moreover $v(l)\ge[\sigma=0]$, $\lambda$ is a unit and $v(\tau_l)\ge-2$. So each pole term has Gauss valuation at least
$\nu_\sigma+o_\sigma(E)+o_\sigma(E')\ge\mu$.

\emph{Splitting by classes.} Put $x=-\sigma+pu$. The integers $x\ge1$ are exactly the numbers $pu-\sigma$ with
$0\le\sigma<p$ and $u\ge1$. So $\mathcal G(Q)=\sum_\sigma\lambda^{-\sigma}\mathcal G_p(Q(-\sigma+pu))$ for every
polynomial $Q$, where $\mathcal G_p$ is $\mathcal G$ with $\lambda^p$ in place of $\lambda$. Since $\lambda$ is
$p$-integral, $\lambda^p\equiv\lambda\pmod p$, so $1-\lambda^p$ is a unit and $\lambda^p/(1-\lambda^p)$ is $p$-integral. So
\eqref{tp:eq:Gbound} for $\lambda^p$ with $f=0$ gives $v(\mathcal G_p(g))\ge\min_{0\le i\le\deg g}v(g(i))$ for every polynomial $g$. With
$\phi_\sigma(u)=\Phi(-\sigma+pu)$ we have $\Phi'(-\sigma+pu)=p^{-1}\phi_\sigma'(u)$. So it suffices to show
$v(\phi_\sigma'(i))\ge\mu+1$ for all $\sigma$ and all integers $i\ge0$.

\emph{The local form.} Fix $\sigma$. Let $K_\sigma$ be the set of $k\ge0$ with $1\le\sigma+pk\le4n$ and
$K'_\sigma\subset K_\sigma$ those with $\sigma+pk\le n$. At $x=-\sigma+pu$ the factors $x+l$ with $l=\sigma+pk$ equal
$p(u+k)$, and the others are $(l-\sigma)+pu$ with $l-\sigma$ a unit. Hence
\[
 D_n(x)=p^{a_\sigma}\prod_{k\in K'_\sigma}(u+k)\,N(u),\qquad D_{4n}(x)=p^{c_\sigma}\prod_{k\in K_\sigma}(u+k)\,M(u),
\]
with $N,M\in\Z[u]$ of the form required for denominators in $\mathcal O$. Write $E(x)=p^ou^oH(u)$ and
$E'(x)=p^{o'}u^{o'}H'(u)$ with $o=o_\sigma(E)$, $o'=o_\sigma(E')$ and $H,H'\in\Z_{(p)}[u]$. Then
\[
 \Psi(u):=xR(x)=p^{\epsilon}\frac{g(u)}{\prod_{k\in S}(u+k)},\qquad S=K_\sigma\setminus K'_\sigma,
\]
with $\epsilon=3a_\sigma-c_\sigma+o+o'+[\sigma=0]$ and
$g=p^{-[\sigma=0]}(-\sigma+pu)u^{o+o'}\prod_{k\in K'_\sigma}(u+k)^2N^3HH'/M\in\mathcal O$. The elements of $S$ are
distinct integers in $[0,p-1]$, since $\sigma+pk\le4n<p^2$. So
$1/\prod_{k\in S}(u+k)=\sum_{k\in S}\eta_k/(u+k)$ with $\eta_k=1/\prod_{k'\in S,k'\ne k}(k'-k)$ a unit. Hence
\[
 \Psi=p^{\epsilon}A+p^{\epsilon}\sum_{k\in S}\frac{\eta_kg(-k)}{u+k},\qquad
 A=\sum_{k\in S}\eta_k\frac{g(u)-g(-k)}{u+k}\in\mathcal O .
\]

\emph{Cancellation of the poles.} From $\Phi=xR-\sum_lR_l+\sum_llR_l/(x+l)$ we get
\[
 \phi_\sigma=\Psi-\sum_lR_l+\sum_{l\equiv\sigma}\frac{lR_l}{p(u+k_l)}+\sum_{l\not\equiv\sigma}\frac{lR_l}{(l-\sigma)+pu},
\]
with $l=\sigma+pk_l$. The residues $R_l$ with $l\le n$ vanish, since $D_n(-l)=0$, so the third sum has poles only at
the points $u=-k$ with $k\in S$. The function $\phi_\sigma$ is a polynomial, and the last sum has no poles at integers. So the
principal parts at the points $u=-k$, $k\in S$, cancel between $\Psi$ and the third sum. Therefore
\begin{gather*}
 \phi_\sigma=p^{\epsilon}A-\sum_lR_l+\sum_{l\not\equiv\sigma}\frac{lR_l}{(l-\sigma)+pu},\\
 \phi_\sigma'(u)=p^\epsilon A'(u)-\sum_{l\not\equiv\sigma}\frac{p\,lR_l}{((l-\sigma)+pu)^2}.
\end{gather*}
At an integer $u$ the first term has valuation at least $\epsilon=\nu_\sigma+o+o'+1\ge\mu+1$, since $A'\in\mathcal O$.
By \eqref{tp:eq:resval} for the class of $l$, each term of the sum has valuation at least
$1+v(R_l)\ge\mu+3$.
\end{proof}

\begin{remark}\label{tp:rem:medium}
The formal proof reaches the same entry bound through an explicit decomposition of the polynomial and pole parts over
$\Z_p$, by classes of poles, with jets of the basis at each class. The argument above uses only values at integers and
the ring $\mathcal O$. The statement and the weights are Tang's.
\end{remark}

\emph{The basis.} Put $h_\sigma=c_\sigma-2a_\sigma$ for $\sigma\ne0$, $h_0=q_3-q_1$ and $\delta=q_4-q_1-q_3$. Then
$\delta\in\{0,1\}$. Since $p\le n$ we have $a_\sigma\le q_1+1\le2q_1\le c_\sigma/2$, so $h_\sigma\ge0$. Also
$\sum_\sigma h_\sigma+\delta=4n-2n=2n$, since $\sum_\sigma c_\sigma=4n$, $\sum_\sigma a_\sigma=n$, $a_0=q_1$ and
$c_0=q_4$. Put $\Pi=\prod_\sigma(x+\sigma)^{h_\sigma}$ and
\[
 e_{\sigma,t}=(x+\sigma)^t\prod_{\sigma'\ne\sigma}(x+\sigma')^{h_{\sigma'}}\quad(0\le t<h_\sigma),
\]
together with $e_*=\Pi$ when $\delta=1$. These are $2n$ monic integer polynomials of degree below $2n$.

\begin{lemma}\label{tp:lem:basis}
The coefficient matrix $T$ of this basis satisfies $v(\det T)=0$. The local orders satisfy
$o_\sigma(e_{\sigma,t})\ge t$, $o_{\sigma'}(e_{\sigma,t})\ge h_{\sigma'}$ for $\sigma'\ne\sigma$, and
$o_{\sigma'}(e_*)\ge h_{\sigma'}$.
\end{lemma}

\begin{proof}
Suppose an $\F_p$-combination $\sum\xi_{\sigma,t}e_{\sigma,t}+\xi_*e_*$ vanishes modulo $p$. The polynomial $e_*$ is monic
of degree $2n-1$, and the others have smaller degree, so $\xi_*=0$. Reduce modulo $\Pi$ and use the Chinese remainder
theorem for the coprime factors $(x+\sigma)^{h_\sigma}$ over $\F_p$. In the component of $\sigma$ only the
$e_{\sigma,t}$ survive, and they are $(x+\sigma)^t$ times a unit. They are independent, so all $\xi$ vanish. The local
orders follow from $x+\sigma'=(\sigma'-\sigma)+pu$ at $x=-\sigma+pu$, which equals $pu$ for $\sigma'=\sigma$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{tp:prop:medium}]
Put $T_\sigma=\nu_\sigma+2h_\sigma$. For $\sigma\ne0$, $T_\sigma=c_\sigma-a_\sigma-1$, and $c_\sigma-a_\sigma$ counts
the $l\equiv\sigma$ in an interval of length $3n$, so $q_3-1\le T_\sigma\le q_3$. For $\sigma=0$,
$T_0=3q_1-q_4+2(q_3-q_1)=q_3-\delta$. Give $e_{\sigma,t}$ the weight $w=\nu_\sigma+2t$ and $e_*$ the weight $q_3-1$.
We claim $w(e)\le\nu_{\sigma'}+2o_{\sigma'}(e)$ for every basis vector $e$ and every class $\sigma'$. For $e_{\sigma,t}$
and $\sigma'=\sigma$ this follows from $o_\sigma(e_{\sigma,t})\ge t$. In the other cases
$o_{\sigma'}(e)\ge h_{\sigma'}$, so the right side is at least $T_{\sigma'}\ge q_3-1$. The left side is $q_3-1$ for
$e_*$, and at most $\nu_\sigma+2(h_\sigma-1)=T_\sigma-2\le q_3-2$ for $e_{\sigma,t}$. By Proposition~\ref{tp:prop:entry} the Gram matrix of the
basis has entries with $\vG\ge\frac12(w(e)+w(e'))$. Lemma~\ref{tp:lem:det}(a), Lemma~\ref{tp:lem:gram}(c),(d) and
Lemma~\ref{tp:lem:basis} give $\vG(\tilde Q_n)\ge\sum w+N_p(n)$.

We compute $\sum w$. For $\sigma\ne0$ the class gives
$\sum_{t<h_\sigma}(\nu_\sigma+2t)=h_\sigma(\nu_\sigma+h_\sigma-1)=(c_\sigma-2a_\sigma)(a_\sigma-2)$. For $\sigma=0$, with
$q_4=q_1+q_3+\delta$, the class and $e_*$ give $h_0(3q_1-q_4+h_0-1)+\delta(q_3-1)=(q_4-2q_1)(q_1-1)$. So
\[
 \sum w=\sum_{\sigma}(c_\sigma-2a_\sigma)(a_\sigma-2)+q_4-2q_1 .
\]
Write $n=q_1p+\rho_1$, $2n=q_2p+\rho_2$ and $4n=q_4p+\rho_4$ with $0\le\rho_k<p$. Index the classes by
$j\in[1,p]$. Then $a=q_1+[j\le\rho_1]$ and $c=q_4+[j\le\rho_4]$, and summing over $j$ gives
\begin{multline*}
 \sum_\sigma(c_\sigma-2a_\sigma)(a_\sigma-2)=p(q_4-2q_1)(q_1-2)\\
 +(q_4-4q_1+2)\rho_1+(q_1-2)\rho_4+\min(\rho_1,\rho_4).
\end{multline*}
Also $\sum_{i<2n}\lfloor i/p\rfloor=pq_2(q_2-1)/2+q_2\rho_2$. Inserting $\rho_k=kn-q_kp$ and collecting terms gives
$\sum w+N_p(n)=M_p(n)$.
\end{proof}

\subsection{Outer primes}\label{tp:ssec:outer}
Let $p\ge5$, $p\nmid ab(b-a)$ and $n<p\le4n$. Then $4n<p^2$. Put
\[
 \Omega_p(n)=\begin{cases}
 3n-p+2,& 3p\le4n,\\
 5p-7n+1,& 4n<3p,\ 2p\le3n,\\
 p-n+1,& 3n<2p,\ p\le2n,\\
 3p-7n-1,& 2n<p\le3n,\\
 2n-1,& 3n<p\le4n.
 \end{cases}
\]

\begin{proposition}\label{tp:prop:outer}
Under these assumptions $\vG(\tilde Q_n)\ge \Omega_p(n)$.
\end{proposition}

\begin{proof}
\emph{The raw bound.} The Hankel entry is $\Lambda_X(W_nx^{i+j})=V_{ij}+\sum_l\gamma_l(-l)^{i+j}$ with
$\gamma_l=\varrho_l\,l\lambda^{-l}(X-\tau_l)$, where $\varrho_l$ is the residue of $W_n$ at $-l$ and $V_{ij}$ is
$\Lambda_X$ of the polynomial part of $D_n^3x^{i+j}/D_{4n}$. That polynomial part has integer coefficients, so
$\vG(V_{ij})\ge0$ as in Proposition~\ref{tp:prop:fallback}(b). For $n<l\le4n$,
$\varrho_l=\pm(l-1)!^2/((l-n-1)!^3(4n-l)!)$, so
\[
 v(\varrho_l)=2\Bigl\lfloor\frac{l-1}p\Bigr\rfloor-3\Bigl\lfloor\frac{l-1-n}p\Bigr\rfloor-\Bigl\lfloor\frac{4n-l}p\Bigr\rfloor,
\]
and $\vG(X-\tau_l)\ge-2[p\le l]$. Put $w(l)=v(\varrho_l)+[p\mid l]-2[p\le l]$ for $l>n$ and $w(l)=16n+4$ for $l\le n$,
where $\gamma_l=0$. In each class order the poles by decreasing $l$. Then $w$ is nondecreasing along each class: if
$n<l$ and $l+p\le4n$, the three floors change by $+2$, $-3$ and $+1$, so $w(l+p)-w(l)=-2[l<p]\le0$, and $w(l)\le16n+4$
always. Lemma~\ref{tp:lem:rankone} with the nodes $-l$ gives
$\vG(Q_n)\ge\sum_\sigma\sum_{k<C_\sigma}\min(w(l_{\sigma,k})+2k,0)$, where $l_{\sigma,k}$ is the $(k+1)$-st largest pole
of the class and $C_\sigma$ the size of the class.

\emph{The slot weights.} Let $N_\sigma$ be the number of poles $l\le n$ in the class. For $k<C_\sigma-N_\sigma$ and
$l=l_{\sigma,k}$ the class has $k$ poles above $l$, so $\lfloor(4n-l)/p\rfloor=k$, $\lfloor(l-1)/p\rfloor=C_\sigma-1-k$
for $\sigma\ne0$, and $\lfloor(l-1-n)/p\rfloor=C_\sigma-1-k-N_\sigma$. This gives
$w(l)=3N_\sigma-C_\sigma+1+[\sigma=0]-2[p\le l]$ for $\sigma\ne0$, and the same formula holds for $\sigma=0$. The
slots with $k\ge C_\sigma-N_\sigma$ contribute $0$.

\emph{The classes.} Let $L_4=q_4\in\{1,2,3\}$ and $\rho=4n-L_4p$. Index the classes by $j\in[1,p]$. For $j<p$ we have
$N=[j\le n]$, since $p>n$, and $C=L_4+[j\le\rho]$. The smallest pole of the class is $j<p$, and all others exceed $p$.
For $j=p$ we have $N=0$ and $C=L_4$. Summing $\min(w+2k,0)$ over the slots gives, per class,
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
class & $j\le n$ & $C$ & contribution\\
\midrule
(i) & yes & $L_4+1$ & $-(L_4-1)$\\
(ii) & yes & $L_4$ & $-\max(L_4-2,0)$\\
(iii) & no & $L_4+1$ & $-3L_4$\\
(iv) & no & $L_4$ & $-3(L_4-1)$\\
(v) $j=p$ & no & $L_4$ & $-1,-2,-4$ for $L_4=1,2,3$\\
\bottomrule
\end{tabular}
\end{center}
For instance in type (iii) the weights are $-L_4-2+2k$ for $k<L_4$ and $L_4$ for $k=L_4$, with sum of negative parts
$-3L_4$. Also $N_p(n)=2nL_4-2\max(2n-p,0)$, since $\lfloor i/p\rfloor\le1$ for $i<2n<2p$.

\emph{The five ranges.} In each range of $\Omega$ we count the classes and add $N_p(n)$.
\begin{itemize}[leftmargin=*]
\item $3p\le4n$: $L_4=3$, $\rho=4n-3p<n$. Types (i), (ii), (iv) occur $\rho$, $n-\rho$, $p-1-n$ times. The sum is
 $-2\rho-(n-\rho)-6(p-1-n)-4=n-3p+2$, and $N_p(n)=2n+2p$.
\item $4n<3p$, $2p\le3n$: $L_4=2$, $\rho=4n-2p\ge n$. Types (i), (iii), (iv) occur $n$, $\rho-n$, $p-1-\rho$ times. The
 sum is $-n-6(\rho-n)-3(p-1-\rho)-2=3p-7n+1$, and $N_p(n)=2p$.
\item $3n<2p\le4n$: $L_4=2$, $\rho<n$. Types (i), (ii), (iv) occur $\rho$, $n-\rho$, $p-1-n$ times. The sum is
 $-\rho-3(p-1-n)-2=-p-n+1$, and $N_p(n)=2p$.
\item $2n<p\le3n$: $L_4=1$, $\rho=4n-p\ge n$. Types (i), (iii), (iv) occur $n$, $3n-p$, $2p-4n-1$ times. The sum is
 $-3(3n-p)-1$, and $N_p(n)=2n$.
\item $3n<p\le4n$: $L_4=1$, $\rho<n$. The sum is $-1$, and $N_p(n)=2n$.
\end{itemize}
In each case the sum plus $N_p(n)$ is $\Omega_p(n)$. Lemma~\ref{tp:lem:gram}(d) finishes the proof.
\end{proof}

\subsection{The profile}\label{tp:ssec:profile}
For $0<x\le1$ define
\begin{multline*}
 \varpi(x)=3\Bigl\lfloor\frac4x\Bigr\rfloor-6\Bigl\lfloor\frac1x\Bigr\rfloor-4\Bigl\lfloor\frac2x\Bigr\rfloor-6\\
 +x\Bigl(\Bigl\lfloor\frac1x\Bigr\rfloor\Bigl(2\Bigl\lfloor\frac1x\Bigr\rfloor-\Bigl\lfloor\frac4x\Bigr\rfloor+2\Bigr)
 +\Bigl\lfloor\frac2x\Bigr\rfloor\Bigl(\Bigl\lfloor\frac2x\Bigr\rfloor+1\Bigr)\Bigr)\\
 +\min\Bigl(1-x\Bigl\lfloor\frac1x\Bigr\rfloor,\,4-x\Bigl\lfloor\frac4x\Bigr\rfloor\Bigr).
\end{multline*}
At $x=p/n$ we have $\lfloor k/x\rfloor=q_k$. Hence
\begin{equation}\label{tp:eq:Mprofile}
 M_p(n)=n\varpi(p/n)+q_4-2q_1\ge n\varpi(p/n),
\end{equation}
since $q_4\ge4q_1$. The function $\varpi$ is piecewise affine. Let $A\ge1$ be an integer and $A<1/x<A+1$. Put
$\upsilon=1/x-A$. Then $\lfloor1/x\rfloor=A$, $\lfloor2/x\rfloor=2A+\lfloor2\upsilon\rfloor$,
$\lfloor4/x\rfloor=4A+\lfloor4\upsilon\rfloor$, $1-xA=x\upsilon$ and $4-x\lfloor4/x\rfloor=x\{4\upsilon\}$.
Substituting gives the following table.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}cc@{}}
\toprule
$\upsilon$ & $\varpi(x)$\\
\midrule
$(0,\frac14)$ & $(2A^2+3A)x-2A-5$\\
$(\frac14,\frac13)$ & $(2A^2-A-1)x-2A+1$\\
$(\frac13,\frac12)$ & $(2A^2+2A)x-2A-2$\\
$(\frac12,\frac23)$ & $(2A^2+2A)x-2A$\\
$(\frac23,\frac34)$ & $(2A^2+5A+2)x-2A-3$\\
$(\frac34,1)$ & $(2A^2+A-1)x-2A+3$\\
\bottomrule
\end{tabular}
\end{center}
The minimum is $x\upsilon$ when $\lfloor4\upsilon\rfloor\le3\upsilon$, that is on the first, third and fifth
intervals, and $x\{4\upsilon\}$ otherwise.

The integral of the profile over each interval $[1/(A+1),1/A]$ is a rational function of $A$. Its sum over $A$ is the
medium-prime constant. Partial fractions reduce the sum to harmonic numbers $H_m=\sum_{k\le m}1/k$.

\begin{lemma}\label{tp:lem:cells}
For every integer $A\ge1$,
\[
 \int_{1/(A+1)}^{1/A}\varpi(x)\,dx=\mathcal I(A):=-\frac{384A^4+768A^3+563A^2+179A+21}{\mathcal D(A)}<0,
\]
where $\mathcal D(A)=A(A+1)(2A+1)(3A+1)(3A+2)(4A+1)(4A+3)$. For every integer $N\ge1$,
\[
 \int_{1/(N+1)}^1\varpi(x)\,dx=\sum_{A=1}^N\mathcal I(A)\ge c_{\rm med}=28\log2-\frac92\log3-\frac{181}{12}.
\]
\end{lemma}

\begin{proof}
The interval $\upsilon\in(\alpha,\beta)$ corresponds to $x\in(1/(A+\beta),1/(A+\alpha))$, and
$\int_u^v(cx+d)\,dx=c(v^2-u^2)/2+d(v-u)$. The endpoints are $\frac1A$, $\frac4{4A+1}$, $\frac3{3A+1}$,
$\frac2{2A+1}$, $\frac3{3A+2}$, $\frac4{4A+3}$ and $\frac1{A+1}$. Adding the six integrals over the common denominator
$\mathcal D(A)$ gives $\mathcal I(A)$. The numerator and $\mathcal D(A)$ are positive for $A\ge1$, so $\mathcal I(A)<0$.

The partial fraction decomposition of $\mathcal I(A)$ is
\[
 \mathcal I(A)=-\frac72\Bigl(\frac1A+\frac1{A+1}\Bigr)+\frac{16}{4A+1}+\frac{16}{4A+3}+\frac4{2A+1}-\frac{9/2}{3A+1}-\frac{9/2}{3A+2},
\]
as one checks by clearing denominators. For $M\ge1$ put
\[
 C(M)=16H_{4M}-4H_{2M}-\frac92H_{3M}-\frac{15}2H_M+\frac7{2M}-\frac{181}{12}.
\]
With $H_4=\frac{25}{12}$, $H_3=\frac{11}6$, $H_2=\frac32$ and $H_1=1$ we get $C(1)=0$. We claim
$C(A+1)-C(A)=\mathcal I(A)$ for $A\ge1$. Indeed $H_{4A+4}-H_{4A}=\sum_{i=1}^4\frac1{4A+i}$, and similarly for
$3A$, $2A$ and $A$. In the difference, the terms with denominators $4A+2$ and $2A+1$ give
$\frac{16}{4A+2}-\frac4{2A+1}=\frac4{2A+1}$. The terms with denominators $4A+4$, $2A+2$, $3A+3$ and $A+1$ give
\[
 \Bigl(4-2-\frac32-\frac{15}2+\frac72\Bigr)\frac1{A+1}=-\frac7{2(A+1)},
\]
and with $-\frac7{2A}$ this is $-\frac72(\frac1A+\frac1{A+1})$. The remaining terms are
$\frac{16}{4A+1}+\frac{16}{4A+3}-\frac{9/2}{3A+1}-\frac{9/2}{3A+2}$. So the difference is the partial fraction form
of $\mathcal I(A)$. By induction,
$\sum_{A=1}^N\mathcal I(A)=C(N+1)$.

As $M\to\infty$, $H_m=\log m+\gamma+o(1)$ with Euler's constant $\gamma$. The coefficients of $H$ in $C(M)$ sum to
$16-4-\frac92-\frac{15}2=0$, so $\gamma$ and $\log M$ cancel, and
\[
 C(M)\to16\log4-4\log2-\frac92\log3-\frac{181}{12}=c_{\rm med}.
\]
Since every $\mathcal I(A)$ is negative, the partial sums $C(N+1)$ decrease to $c_{\rm med}$. So each of them is at
least $c_{\rm med}$.
\end{proof}

\begin{remark}
The integrals $\mathcal I(A)$ are Tang's, and he bounds their sum below by $-\frac{523}{840}$. The closed form of the
sum is our derivation. Numerically $c_{\rm med}=-0.6189675\ldots$, and $\frac72+c_{\rm med}=c_0$.
\end{remark}

\subsection{Sums over primes}\label{tp:ssec:sums}
We use the prime number theorem in the form $\vartheta(x)=\sum_{p\le x}\log p=x+o(x)$ \cite{Davenport}. Abel summation
gives $\sum_{p\le x}p\log p=x\vartheta(x)-\int_2^x\vartheta(t)\,dt=\frac12x^2+o(x^2)$. The prime powers $p^k\le x$ with $k\ge2$ satisfy $\sum\log p=\sum_{k\ge2}\vartheta(x^{1/k})=O(\sqrt x\log^2x)$.

\begin{lemma}\label{tp:lem:pnt}
Let $0<u<v$ and $\alpha,\beta\in\R$. Then
$\sum_{un<p\le vn}(\alpha p+\beta n)\log p=\bigl(\frac\alpha2(v^2-u^2)+\beta(v-u)\bigr)n^2+o(n^2)$, and the same holds
with strict inequalities at either end.
\end{lemma}

\begin{proof}
This follows from the two asymptotic formulas. Changing an endpoint adds or removes at most one prime, at a cost of
$O(n\log n)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:tang}]
Let $S$ be the set of primes dividing $ab(b-a)$. For large $n$ we have $\delta n>\max S$, $\delta n\ge5$ and
$n>4(N+1)^2$. Every prime $p>\delta n$ then satisfies $p\notin S$, $p\ge5$ and $p^2>n^2/(N+1)^2>4n$. Recall that
$v_p(\cont\tilde Q_n)=\vG(\tilde Q_n)$.

(a) By Proposition~\ref{tp:prop:fallback}(a),
\[
 \sum_{4<p\le\delta n,\,p\notin S}v_p(\cont\tilde Q_n)\log p\ge-4n\sum_{p\le\delta n}L_p(n)\log p .
\]
Since $\lfloor\log_p(7n-2)\rfloor-1\le\#\{k\ge2:p^k\le7n\}$, the last sum is at most
$\vartheta(\delta n)+\sum_{p^k\le7n,\,k\ge2}\log p=\delta n+o(n)$.

(b) By Proposition~\ref{tp:prop:medium} and \eqref{tp:eq:Mprofile}, the sum is at least
\[
 \sum_{\delta n<p\le n}n\varpi(p/n)\log p .
\]
The interval $[\delta,1]$ is the union of $6N$ intervals on whose
interiors $\varpi$ is affine. The function $\varpi$ is bounded on $[\delta,1]$.
We apply Lemma~\ref{tp:lem:pnt} on each interval. The primes at the endpoints cost $O(n\log n)$. This gives
\[
 \sum_{\delta n<p\le n}n\varpi(p/n)\log p=n^2\int_\delta^1\varpi+o(n^2).
\] Lemma~\ref{tp:lem:cells} with $\delta=1/(N+1)$
gives (b).

(c) By Proposition~\ref{tp:prop:outer} the sum is at least $\sum_{n<p\le4n}\Omega_p(n)\log p$. On the five ranges
$\Omega$ is $\alpha p+\beta n$ plus a constant, and the constants contribute $O(n)$. By Lemma~\ref{tp:lem:pnt}
the sum is $n^2$ times
\begin{multline*}
 \int_1^{4/3}(3-x)\,dx+\int_{4/3}^{3/2}(5x-7)\,dx+\int_{3/2}^2(x-1)\,dx+\int_2^3(3x-7)\,dx+\int_3^42\,dx\\
 =\frac{11}{18}+\frac1{72}+\frac38+\frac12+2=\frac72,
\end{multline*}
up to $o(n^2)$.

(d) This is Proposition~\ref{tp:prop:fallback}(b).
\end{proof}

The proof of Theorem~\ref{thm:content} uses one more step. Let $p>4n$. For $n$ large, $p\notin S$. So
$v_p(\tilde d_n)=-v_p(\cont\tilde Q_n)\le0$, and
\[
 \log\tilde d_n=\sum_pv_p(\tilde d_n)\log p\le-\sum_{p\le4n}v_p(\cont\tilde Q_n)\log p .
\]
The primes $p\le4n$ split into $S$, the primes $p\le4$ outside $S$ and the three ranges of
Proposition~\ref{prop:tang}, as in the proof of Theorem~\ref{thm:content}.

\section{Formalization}\label{sec:lean}
\raggedbottom

Theorem~\ref{thm:main} is formalized in Lean~4 \cite{Lean4} with Mathlib \cite{Mathlib}, together with every theorem,
proposition and lemma its proof uses. The remarks are not part of the formalization. The public statement is the
theorem \lean{Li2IrrationalityMeasure.li2_measure_general} in \lean{SolutionLi2.lean}, against the statement file
\lean{ChallengeLi2.lean}, of the repository
\begin{center}
\FormalizationLink
\end{center}
Its statement uses only Mathlib. The number $\Li_2(a/b)$ is written as the series
$\sum_{k\ge0}(a/b)^{k+1}/(k+1)^2$, the rate $c(a,b)$ is written out, and the table of
Definition~\ref{def:Dlow} is given as rational literals. The conclusion is $q^{-\mu}<|\Li_2(a/b)-p/q|$ for all
integers $p$ and all sufficiently large $q$. The modules contain no \lean{sorry} and no \lean{native_decide}, and
\lean{\#print axioms} reports only \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.

Tang's construction and his local bounds at the primes prime to $ab(b-a)$ are ported from his formalization
\cite{TangLi2} under the Apache License~2.0. The closed form of the medium-prime constant in
Proposition~\ref{prop:tang}(b) is formalized on top of them. The ported files are listed in the repository's
\texttt{NOTICE}. Tang's own files adapt parts of Firsching's formalization of Fauzan's proof \cite{Firsching26}. The
prime number theorem is taken from the PNT+ project \cite{PNTPlus}. The finite checks of Theorem~\ref{thm:types} and
of the certificates of Section~\ref{ssec:cert} are carried out by the Lean kernel in rational arithmetic. Their data
were computed with floating-point optimization and the interval arithmetic of Arb \cite{Arb}, and they play no role in
the proof beyond satisfying the checks.

\section*{Disclosure of AI use}
The mathematics, the Lean formalization, the certificate generators and the text of this paper were produced by AI
systems at the request of the author. The author posed the problems, directed the work and is responsible for the
paper. The systems were Claude Opus~5.5, Claude Sonnet~5.5 and Claude Haiku~5.5 (Anthropic), running in Claude Code,
and GPT-6.1 Sol (OpenAI), running in Codex. The construction and the irrationality proof of $\Li_2(1/2)$ are due to
Tang \cite{TangLi2}.

\subsection*{Acknowledgements}
We thank Qian Tang for releasing his formalization, the authors of Mathlib and of the PNT+ project, and Moritz
Firsching for his formalization of Fauzan's proof.

\appendix
\section{The table of nodes}\label{app:table}

Table~\ref{tab:nodes} summarizes the $37$ nodes of Definition~\ref{def:Dlow}: the node $\lambda_k$ ($\pm$ for a
lattice node, which serves both signs), its frame, $t_k$, the number of entries, the range of $\rho_k$ and the largest
$D_k$. The exact rational entries are part of the formal statement.

\begin{table}[htbp]
\centering
\caption{The nodes.}\label{tab:nodes}
\begin{tabular}{@{}lcrrcr@{}}
\toprule
node & frame & $t_k$ & entries & $\rho_k$ & $\max D_k$\\
\midrule
$\pm1/2$ & lattice & 0.6931 & 6 & 14.5--16 & $-4.5932$ \\
$\pm1/3$ & lattice & 1.0986 & 1 & 17.5 & $-2.6243$ \\
$\pm1/4$ & lattice & 1.3863 & 1 & 18.5 & $-1.6650$ \\
$\pm1/5$ & lattice & 1.6094 & 1 & 20 & $-0.9524$ \\
$\pm1/6$ & lattice & 1.7918 & 1 & 20.5 & $-0.5379$ \\
$\pm2/13$ & lattice & 1.8718 & 14 & 22.3--23.55 & $-0.1476$ \\
$\pm2/15$ & lattice & 2.0149 & 7 & 22.5--24.5 & $0.2020$ \\
$\pm1/8$ & lattice & 2.0794 & 1 & 22 & $0.1472$ \\
$\pm2/17$ & lattice & 2.1401 & 6 & 23.5--25 & $0.4905$ \\
$\pm2/19$ & lattice & 2.2513 & 14 & 23.95--25.2 & $0.7348$ \\
$\pm1/10$ & lattice & 2.3026 & 1 & 22.9 & $0.5739$ \\
$\pm2/23$ & lattice & 2.4423 & 14 & 24.8--26.05 & $1.1294$ \\
$\pm2/25$ & lattice & 2.5257 & 15 & 25.2--26.45 & $1.2933$ \\
$\pm1/14$ & lattice & 2.6391 & 1 & 23.4 & $0.8978$ \\
$\pm2/33$ & lattice & 2.8034 & 14 & 26.45--27.7 & $1.8041$ \\
$\pm2/37$ & lattice & 2.9178 & 16 & 26.95--28.2 & $2.0011$ \\
$\pm2/39$ & lattice & 2.9704 & 18 & 27.2--28.45 & $2.0904$ \\
$\pm1/20$ & lattice & 2.9957 & 1 & 23.5 & $0.8591$ \\
$\pm1/26$ & lattice & 3.2581 & 3 & 24--30 & $2.5675$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{The nodes (continued).}
\begin{tabular}{@{}lcrrcr@{}}
\toprule
node & frame & $t_k$ & entries & $\rho_k$ & $\max D_k$\\
\midrule
$\pm1/33$ & lattice & 3.4965 & 4 & 24.5--30.5 & $2.8818$ \\
$\pm1/55$ & lattice & 4.0073 & 3 & 28.5--33.5 & $3.6539$ \\
$\pm1/90$ & lattice & 4.4998 & 3 & 31--36 & $4.3096$ \\
$\pm1/148$ & lattice & 4.9972 & 3 & 33.5--38.5 & $4.9298$ \\
$\pm1/403$ & lattice & 5.9989 & 3 & 38.5--43.5 & $6.0988$ \\
$-1/2$ & $\Gamma_2$ & 0.6931 & 21 & 13.5--18.5 & $0.1226$ \\
$-1/3$ & $\Gamma_3$ & 1.0986 & 21 & 15--20 & $0.3465$ \\
$-1/4$ & $\Gamma_4$ & 1.3863 & 21 & 16--21 & $0.5109$ \\
$-1/5$ & $\Gamma_4$ & 1.6094 & 20 & 17.25--22 & $0.7657$ \\
$-2/11$ & $\Gamma_{15}$ & 1.7047 & 20 & 19.75--24.5 & $1.0672$ \\
$-1/6$ & $\Gamma_{15}$ & 1.7918 & 20 & 18.25--23 & $0.9669$ \\
$-2/15$ & $\Gamma_{15}$ & 2.0149 & 20 & 21--25.75 & $1.4102$ \\
$-2/25$ & $\Gamma_{15}$ & 2.5257 & 21 & 23--28 & $1.9449$ \\
$-1/13$ & $\Gamma_{15}$ & 2.5649 & 20 & 20--24.75 & $1.3212$ \\
$-1/20$ & $\Gamma_{15}$ & 2.9957 & 21 & 20--25 & $1.0338$ \\
$-2/41$ & $\Gamma_{15}$ & 3.0204 & 21 & 25--30 & $2.4113$ \\
$-2/65$ & $\Gamma_{15}$ & 3.4812 & 21 & 27.5--32.5 & $2.8658$ \\
$-1/33$ & $\Gamma_{15}$ & 3.4965 & 21 & 21.5--26.5 & $1.2118$ \\
\bottomrule
\end{tabular}
\end{table}

\bibliographystyle{amsplain}
\bibliography{refs}

@article{Hata93dilog,
  author  = {Hata, Masayoshi},
  title   = {Rational approximations to the dilogarithm},
  journal = {Trans. Amer. Math. Soc.},
  volume  = {336},
  number  = {1},
  year    = {1993},
  pages   = {363--387},
  doi     = {10.1090/S0002-9947-1993-1147401-5}
}

@article{RhinViola05,
  author  = {Rhin, Georges and Viola, Carlo},
  title   = {The permutation group method for the dilogarithm},
  journal = {Ann. Sc. Norm. Super. Pisa Cl. Sci. (5)},
  volume  = {4},
  number  = {3},
  year    = {2005},
  pages   = {389--437},
  doi     = {10.2422/2036-2145.2005.3.02}
}

@article{RhinViola19,
  author  = {Rhin, Georges and Viola, Carlo},
  title   = {Linear independence of {$1$}, {${\rm Li}_1$} and {${\rm Li}_2$}},
  journal = {Mosc. J. Comb. Number Theory},
  volume  = {8},
  number  = {1},
  year    = {2019},
  pages   = {81--96},
  doi     = {10.2140/moscow.2019.8.81}
}

@misc{ZhangLi2Half,
  author       = {Zhang, Ruiyi},
  title        = {Irrationality of the dilogarithm at {$1/2$}},
  year         = {2026},
  howpublished = {Web preprint, \url{https://ryzfsu.github.io/html/li2-half-irrationality/}, page generated November 3, 2026}
}

@misc{Prellberg26,
  author        = {Prellberg, Thomas},
  title         = {Three irrationality results for the dilogarithm: {R}hin--{V}iola and {V}iola--{Z}udilin constructions at {$-1/4$}, {$1/5$}, and {$-1/3$}},
  year          = {2026},
  note          = {Preprint, 7 September 2026, \href{https://arxiv.org/abs/2609.06895}{arXiv:2609.06895}},
  eprint        = {2609.06895},
  archivePrefix = {arXiv},
  primaryClass  = {math.NT}
}

@misc{TanZhang26,
  author        = {Tan, Hu and Zhang, Ying},
  title         = {Uniform cubic bounds for irrational values of the dilogarithm},
  year          = {2026},
  note          = {Preprint, 31 October 2026, \href{https://arxiv.org/abs/2611.01066}{arXiv:2611.01066}},
  eprint        = {2611.01066},
  archivePrefix = {arXiv},
  primaryClass  = {math.NT}
}

@misc{TangLi2,
  author       = {Tang, Qian},
  title        = {Irrationality of {${\rm Li}_2(1/2)$}},
  year         = {2026},
  howpublished = {Lean formalization, \url{https://github.com/dtq1997/li2-half-irrationality}}
}

@misc{LiuLi2Rational,
  author       = {Liu, Si-Qi},
  title        = {{Li2Rational}},
  year         = {2026},
  howpublished = {Lean formalization, \url{https://github.com/siqiliu-tsinghua/Li2Rational}, commit \texttt{b2a61c4}}
}

@misc{CDT2024,
  author        = {Calegari, Frank and Dimitrov, Vesselin and Tang, Yunqing},
  title         = {The linear independence of {$1$}, {$\zeta(2)$}, and {$L(2,\chi_{-3})$}},
  year          = {2024},
  eprint        = {2408.15403},
  note          = {\href{https://arxiv.org/abs/2408.15403}{arXiv:2408.15403}},
  archivePrefix = {arXiv},
  primaryClass  = {math.NT}
}

@article{Apery79,
  author  = {Ap\'ery, Roger},
  title   = {Irrationalit\'e de {$\zeta(2)$} et {$\zeta(3)$}},
  journal = {Ast\'erisque},
  volume  = {61},
  year    = {1979},
  pages   = {11--13}
}

@article{Beukers79,
  author  = {Beukers, Frits},
  title   = {A note on the irrationality of {$\zeta(2)$} and {$\zeta(3)$}},
  journal = {Bull. London Math. Soc.},
  volume  = {11},
  number  = {3},
  year    = {1979},
  pages   = {268--272},
  doi     = {10.1112/blms/11.3.268}
}

@article{RhinViola96,
  author  = {Rhin, Georges and Viola, Carlo},
  title   = {On a permutation group related to {$\zeta(2)$}},
  journal = {Acta Arith.},
  volume  = {77},
  number  = {1},
  year    = {1996},
  pages   = {23--56}
}

@article{Zudilin14,
  author        = {Zudilin, Wadim},
  title         = {Two hypergeometric tales and a new irrationality measure of {$\zeta(2)$}},
  journal       = {Ann. Math. Qu\'ebec},
  volume        = {38},
  number        = {1},
  year          = {2014},
  pages         = {101--117},
  doi           = {10.1007/s40316-014-0016-0},
  eprint        = {1310.1526},
  note          = {\href{https://arxiv.org/abs/1310.1526}{arXiv:1310.1526}},
  archivePrefix = {arXiv}
}

@misc{Giraudin26,
  author        = {Giraudin, David Niedbala},
  title         = {A new upper bound for the irrationality exponent of {$\zeta(2)$}},
  year          = {2026},
  note          = {Preprint, 2 October 2026, \href{https://arxiv.org/abs/2610.02912}{arXiv:2610.02912}},
  eprint        = {2610.02912},
  archivePrefix = {arXiv},
  primaryClass  = {math.NT}
}

@article{Zudilin,
  author        = {Zudilin, Wadim},
  title         = {A determinantal approach to irrationality},
  journal       = {Constr. Approx.},
  volume        = {45},
  number        = {2},
  year          = {2017},
  pages         = {301--310},
  doi           = {10.1007/s00365-016-9333-7},
  eprint        = {1507.05697},
  note          = {\href{https://arxiv.org/abs/1507.05697}{arXiv:1507.05697}},
  archivePrefix = {arXiv}
}

@misc{OpenAI2026,
  author       = {{OpenAI}},
  title        = {Catalan's constant is irrational},
  year         = {2026},
  howpublished = {Preprint dated September 24, 2026, released October 6, 2026, with a Lean formalization, available at
                  \href{https://github.com/openai/math/blob/fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb/preprints/Catalans-constant-is-irrational-September-24-2026/paper.pdf}{the original paper PDF}
                  and \href{https://github.com/openai/math/tree/fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb/lean/OAI/NumberTheory/Catalan}{the Lean formalization}
                  (repository commit \texttt{fd4aeeb}, October 7, 2026)}
}

@misc{OpenAIPi2026,
  author       = {{OpenAI}},
  title        = {The irrationality exponent of {$\pi$} is 2},
  year         = {2026},
  howpublished = {Preprint dated September 24, 2026, released October 6, 2026, with a Lean formalization,
                  \href{https://github.com/openai/math/tree/fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb/preprints/The-irrationality-exponent-of-pi-is-2-September-24-2026}{paper}
                  and \href{https://github.com/openai/math/tree/fd4aeeb2ee4fc729c18d98444fed42fd0529eeeb/lean/OAI/NumberTheory/PiExponent}{Lean formalization}
                  (repository commit \texttt{fd4aeeb})}
}

@misc{LiuJiangZhang26,
  author        = {Liu, Jingwen and Jiang, Kai and Zhang, Pingwen},
  title         = {Irrationality exponents of logarithms of positive rational numbers},
  year          = {2026},
  note          = {Preprint, 7 October 2026, revised 5 November 2026 (v3), \href{https://arxiv.org/abs/2610.10192}{arXiv:2610.10192}},
  eprint        = {2610.10192},
  archivePrefix = {arXiv},
  primaryClass  = {math.NT}
}

@misc{Fauzan2026,
  author       = {Fauzan, Aabir},
  title        = {{$\zeta(5)$} is irrational},
  year         = {2026},
  howpublished = {Preprint v1, September 17, 2026, Zenodo, \href{https://doi.org/10.5281/zenodo.22826419}{doi:10.5281/zenodo.22826419}}
}

@misc{Lai2026,
  author        = {Lai, Li},
  title         = {The linear independence of {$1$}, {$\zeta(3)$}, and {$\zeta(4)$}},
  year          = {2026},
  note          = {Preprint, 5 October 2026 (v2: 15 October 2026), \href{https://arxiv.org/abs/2610.06838}{arXiv:2610.06838}},
  eprint        = {2610.06838},
  archivePrefix = {arXiv},
  primaryClass  = {math.NT}
}

@misc{Firsching26,
  author       = {Firsching, Moritz},
  title        = {Zeta5},
  year         = {2026},
  howpublished = {Lean formalization, \url{https://github.com/mo271/Zeta5}, commit \texttt{7fe7367}}
}

@misc{Litsey2026,
  author       = {Litsey, Sean},
  title        = {An irrationality measure for {C}atalan's constant},
  year         = {2026},
  howpublished = {Hexagon preprint hexagon:2610.00187, \url{https://hexagonmath.org/2610.00187}}
}

@misc{Litsey2026b,
  author       = {Litsey, Sean},
  title        = {Irrationality measures from {L\"owner} determinants},
  year         = {2026},
  howpublished = {Hexagon preprint hexagon:2610.00401, \url{https://hexagonmath.org/2610.00401}}
}

@misc{Litsey2026c,
  author       = {Litsey, Sean},
  title        = {An irrationality measure for {$\zeta(5)$}},
  year         = {2026},
  howpublished = {Manuscript}
}

@misc{Litsey2026d,
  author       = {Litsey, Sean},
  title        = {Irrationality measures for {$a\zeta(3)+b\pi^4$} and {$\zeta(3)/\pi^4$}},
  year         = {2026},
  howpublished = {Manuscript}
}

@article{Nesterenko85,
  author  = {Nesterenko, Yu. V.},
  title   = {On the linear independence of numbers},
  journal = {Vestnik Moskov. Univ. Ser. I Mat. Mekh.},
  number  = {1},
  year    = {1985},
  pages   = {46--49},
  note    = {In Russian; English translation: Moscow Univ. Math. Bull. 40 (1985), no. 1, 69--74}
}

@article{BallRivoal01,
  author  = {Ball, Keith and Rivoal, Tanguy},
  title   = {Irrationalit\'e d'une infinit\'e de valeurs de la fonction z\^eta aux entiers impairs},
  journal = {Invent. Math.},
  volume  = {146},
  number  = {1},
  year    = {2001},
  pages   = {193--207}
}

@misc{Forrester2018Andreief,
  author        = {Forrester, Peter J.},
  title         = {Meet {A}ndr\'eief, {B}ordeaux 1886, and {A}ndreev, {K}harkov 1882--83},
  year          = {2018},
  eprint        = {1806.10411},
  note          = {\href{https://arxiv.org/abs/1806.10411}{arXiv:1806.10411}},
  archivePrefix = {arXiv}
}

@book{SaffTotik,
  author    = {Saff, Edward B. and Totik, Vilmos},
  title     = {Logarithmic Potentials with External Fields},
  series    = {Grundlehren der mathematischen Wissenschaften},
  volume    = {316},
  publisher = {Springer},
  address   = {Berlin},
  year      = {1997},
  doi       = {10.1007/978-3-662-03329-6}
}

@book{Davenport,
  author    = {Davenport, Harold},
  title     = {Multiplicative Number Theory},
  edition   = {Third},
  note      = {Revised and with a preface by H.~L.~Montgomery},
  series    = {Graduate Texts in Mathematics},
  volume    = {74},
  publisher = {Springer},
  address   = {New York},
  year      = {2000}
}

@inproceedings{Mathlib,
  author    = {{The mathlib Community}},
  title     = {The {L}ean mathematical library},
  booktitle = {Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)},
  year      = {2020},
  pages     = {367--381},
  doi       = {10.1145/3372885.3373824}
}

@inproceedings{Lean4,
  author    = {de Moura, Leonardo and Ullrich, Sebastian},
  title     = {The {L}ean 4 theorem prover and programming language},
  booktitle = {Automated Deduction -- CADE 28},
  series    = {Lecture Notes in Computer Science},
  volume    = {12699},
  publisher = {Springer},
  year      = {2021},
  pages     = {625--635},
  doi       = {10.1007/978-3-030-79876-5_37}
}

@article{Arb,
  author        = {Johansson, Fredrik},
  title         = {Arb: efficient arbitrary-precision midpoint-radius interval arithmetic},
  journal       = {IEEE Trans. Comput.},
  volume        = {66},
  number        = {8},
  year          = {2017},
  pages         = {1281--1292},
  eprint        = {1611.02831},
  note          = {\href{https://arxiv.org/abs/1611.02831}{arXiv:1611.02831}},
  archivePrefix = {arXiv}
}

@misc{PNTPlus,
  author       = {{The PrimeNumberTheoremAnd contributors}},
  title        = {The {PNT+} project: a {L}ean formalization of the prime number theorem and related results},
  howpublished = {\url{https://github.com/AlexKontorovich/PrimeNumberTheoremAnd}},
  note         = {The vendored compatibility additions used here are recorded in the repository's \texttt{NOTICE} and \texttt{PORTING.md}}
}

\end{document}